\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx,xcolor,microtype,needspace}
\usepackage[noadjust]{cite}
\usepackage[margin=0.91in]{geometry}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{patterns,arrows.meta,shapes.geometric}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\definecolor{failsK}{RGB}{204,58,52}
\definecolor{holdsK}{RGB}{20,130,85}
\definecolor{archBlue}{RGB}{34,94,168}
\definecolor{archAmber}{RGB}{196,112,18}
\definecolor{archTeal}{RGB}{16,128,136}
\definecolor{archSlate}{RGB}{90,98,110}

\hypersetup{
  pdftitle={Time-Varying Wave Absorption and Broadband Matching Obey Exact Universal Causal Limits},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{openquestion}{Open Question}[section]
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\repart}{Re}

\DeclareMathOperator{\esssup}{ess\,sup}
\renewcommand{\Re}{\repart}

\title[Universal Causal Limits of Time-Varying Wave Absorption and Matching]{Time-Varying Wave Absorption and Broadband Matching Obey Exact Universal Causal Limits}
\author[Dave Goel]{Dave Goel\\[6pt]\normalfont\footnotesize\NoCaseChange{First version: December 13, 2026. This version: December 13, 2026.}}
\subjclass[2020]{Primary 78A45, 94C05, 47A40; Secondary 76Q05, 49K15, 93C05}
\keywords{Rozanov limit, Bode--Fano limit, time-varying metamaterials, causal passive operators, broadband impedance matching, water-filling bound, Hilbert--Schmidt singular values, optimal bang-bang control}

\begin{document}

\begin{abstract}
Classical broadband wave engineering rests on two linear time-invariant (LTI) causality bounds: Rozanov's absorber limit and the Bode--Fano matching limit. Recent demonstrations showed that temporal modulation surpasses both limits for synchronized pulses, leaving open what universal causal laws govern arbitrary linear time-varying (LTV) devices. Here we establish a unified operator-theoretic and physical-storage theory across electromagnetics, acoustics, and circuits. First, input-dependent spectral-ratio Rozanov metrics diverge arbitrarily above the static limit at \emph{every} arrival phase even for passive cavities with vanishing reflected-energy difference. Second, universal periodic and aperiodic LTV-to-LTI domination follows from terminal storage alone, yielding the exact water-filling pulse-energy floor for unknown arrivals. Third, for any causal passive LTV two-port matching an $RC$ load on $[0,T]$, we characterize the exact $\ell^1$-closure of attainable squared singular values ($\sum_j -\ln(1-p_j) \le 2T/(RC)$) and prove finite-window Bode--Fano bounds; within the single-capacitor switched-transformer architecture, we solve the bounded-coupling bang-bang optimum and $K=1/(RC)$ transition, and we construct a pumped slab with contractive carrier reflection yet non-passive sideband power.
\end{abstract}

\maketitle

\section{Introduction and Summary of Main Results}\label{sec:intro}

\subsection{Background and Motivation}\label{subsec:background}

Two foundational causality sum rules anchor classical linear time-invariant (LTI) wave and circuit engineering (Figure~\ref{fig:overview}):

\begin{figure}[p]
\centering
\providecolor{failsK}{RGB}{204,58,52}
\providecolor{holdsK}{RGB}{20,130,85}
\providecolor{archBlue}{RGB}{34,94,168}
\providecolor{archAmber}{RGB}{196,112,18}
\providecolor{archTeal}{RGB}{16,128,136}
\providecolor{archSlate}{RGB}{90,98,110}
\begin{tikzpicture}
\begin{axis}[
  name=axA,
  width=13.00cm, height=5.15cm,
  scale only axis,
  xmin=0, xmax=2.0,
  ymin=-17.5, ymax=32.5,
  xtick={0, 0.5, 1.0, 1.5, 2.0},
  xticklabels={$0$, $\pi/2$, $\pi$, $3\pi/2$, $2\pi$},
  ytick={-15, -10, -5, 0, 10, 20, 30},
  yticklabels={$-15$, $-10$, $-5$, $0$, $+10$, $+20$, $+30$},
  xlabel={Pulse arrival phase $\phi$},
  ylabel={Normalized integral ($\times \pi d$)},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\tiny, at={(0.50,0.555)}, anchor=center, fill=white, fill opacity=0.96,
                draw=black!25, rounded corners=2pt, inner sep=1.6pt, row sep=0.05pt,
                cells={anchor=west}, legend columns=2, column sep=4pt},
  title={(a) Wave absorption (Thms.~\ref{thm:filled-band}--\ref{thm:waterfilling}): spectral ratio vs.\ energy ($\delta = 10^{-3}$)},
  title style={font=\footnotesize\bfseries, anchor=south west, at={(0,1.02)}},
  clip=true,
]
  \addplot[draw=none, fill=holdsK!14, forget plot]
    coordinates {(0,0) (2.0,0) (2.0,1.0) (0,1.0)} \closedcycle;
  \addplot[draw=none, fill=failsK!08, forget plot]
    coordinates {(0,18.3896) (2.0,18.3896) (2.0,32.5) (0,32.5)} \closedcycle;

  \addplot[failsK, line width=1.65pt]
    coordinates {(0.0000,26.4634) (0.0156,26.3580) (0.0312,26.1186) (0.0469,25.7561) (0.0625,25.2877) (0.0781,24.7349) (0.0938,24.1225) (0.1094,23.4762) (0.1250,22.8217) (0.1406,22.1830) (0.1562,21.5821) (0.1719,21.0382) (0.1875,20.5675) (0.2031,20.1830) (0.2188,19.8950) (0.2344,19.7105) (0.2500,19.6338) (0.2539,19.6317) (0.2656,19.6663) (0.2812,19.8066) (0.2969,20.0507) (0.3125,20.3915) (0.3281,20.8188) (0.3438,21.3198) (0.3594,21.8782) (0.3750,22.4751) (0.3906,23.0884) (0.4062,23.6943) (0.4219,24.2671) (0.4375,24.7812) (0.4531,25.2120) (0.4688,25.5379) (0.4844,25.7419) (0.5000,25.8131) (0.5156,25.7477) (0.5312,25.5495) (0.5469,25.2293) (0.5625,24.8043) (0.5781,24.2960) (0.5938,23.7290) (0.6094,23.1290) (0.6250,22.5215) (0.6406,21.9305) (0.6562,21.3780) (0.6719,20.8829) (0.6875,20.4615) (0.7031,20.1268) (0.7188,19.8888) (0.7344,19.7545) (0.7500,19.7282) (0.7656,19.8111) (0.7812,20.0020) (0.7969,20.2964) (0.8125,20.6873) (0.8281,21.1647) (0.8438,21.7153) (0.8594,22.3230) (0.8750,22.9687) (0.8906,23.6304) (0.9062,24.2840) (0.9219,24.9041) (0.9375,25.4647) (0.9531,25.9413) (0.9688,26.3123) (0.9844,26.5605) (1.0000,26.6748) (1.0156,26.6514) (1.0312,26.4937) (1.0469,26.2125) (1.0625,25.8246) (1.0781,25.3516) (1.0938,24.8181) (1.1094,24.2496) (1.1250,23.6717) (1.1406,23.1084) (1.1562,22.5814) (1.1719,22.1099) (1.1875,21.7029) (1.2031,21.3749) (1.2188,21.1402) (1.2344,21.0059) (1.2500,20.9760) (1.2656,21.0519) (1.2812,21.2322) (1.2969,21.5127) (1.3125,21.8862) (1.3281,22.3428) (1.3438,22.8693) (1.3594,23.4495) (1.3750,24.0645) (1.3906,24.6922) (1.4062,25.3087) (1.4219,25.8884) (1.4375,26.4056) (1.4531,26.8359) (1.4688,27.1576) (1.4844,27.3537) (1.5000,27.4134) (1.5156,27.3329) (1.5312,27.1161) (1.5469,26.7739) (1.5625,26.3234) (1.5781,25.7863) (1.5938,25.1872) (1.6094,24.5519) (1.6250,23.9059) (1.6406,23.2735) (1.6562,22.6765) (1.6719,22.1342) (1.6875,21.6628) (1.7031,21.2753) (1.7188,20.9821) (1.7344,20.7901) (1.7500,20.7037) (1.7656,20.7243) (1.7812,20.8507) (1.7969,21.0787) (1.8125,21.4013) (1.8281,21.8085) (1.8438,22.2874) (1.8594,22.8218) (1.8750,23.3927) (1.8906,23.9784) (1.9062,24.5548) (1.9219,25.0964) (1.9375,25.5777) (1.9531,25.9742) (1.9688,26.2642) (1.9844,26.4309) (2.0000,26.4634)};
  \addlegendentry{Spectral ratio $J(\phi)/(\pi d) \in [19.63, 27.41]$}

  \addplot[failsK, densely dashed, line width=1.15pt]
    coordinates {(0,18.3896) (2.0,18.3896)};
  \addlegendentry{Analytic LB $= 18.39\times$ (Thm.~\ref{thm:filled-band})}

  \addplot[holdsK, densely dashed, line width=1.25pt]
    coordinates {(0,1.0) (2.0,1.0)};
  \addlegendentry{Static Rozanov limit $= 1.00\times$}

  \addplot[holdsK, line width=1.55pt]
    coordinates {(0,0.7209) (2.0,0.7209)};
  \addlegendentry{In-band carrier $= 0.721\times$ ($\le 1\times$, Thm.~\ref{thm:lti-dom})}

  \addplot[archBlue, dashdotted, line width=1.55pt]
    coordinates {(0,-13.4074) (2.0,-13.4074)};
  \addlegendentry{Power-before-log mean $= -13.41\times$}

  \node[font=\scriptsize, text=failsK!90!black, anchor=north west, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.4pt, rounded corners=1pt] at (axis cs:0.04, 31.6)
    {\textbf{Apparent breakdown:} $>19.6\times$ static at \emph{every} $\phi$ ($>1{,}911\times$ at $\delta=10^{-5}$, Thm.~\ref{thm:full-wavelength})};

  \node[font=\scriptsize, text=holdsK!90!black, anchor=north east, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.3pt, rounded corners=1pt] at (axis cs:1.96, -3.2)
    {Passive energy band $[0, 1]\times$ (Thm.~\ref{thm:lti-dom})};
  \draw[->, >=Latex, line width=0.75pt, holdsK!90!black] (axis cs:1.62, -2.9) -- (axis cs:1.62, 0.35);

  \node[font=\scriptsize, text=archBlue!90!black, anchor=south east, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.4pt, rounded corners=1pt] at (axis cs:1.96, -12.4)
    {Averaging reflected energy \emph{before} $\ln$: drops to $-13.41\times$ (no net energy gain)};
\end{axis}

\begin{axis}[
  name=axB,
  at={(axA.below south west)}, anchor=above north west, yshift=-0.42cm,
  width=13.00cm, height=5.55cm,
  scale only axis,
  xmode=log,
  xmin=0.42, xmax=18000,
  ymin=0.0, ymax=1.18,
  xtick={0.5, 1, 2, 4, 10, 40, 1000, 10000},
  xticklabels={$0.5$, $1$, $2$, $4$, $10$, $40$, $10^3$, $10^4$},
  ytick={0.0, 0.2, 0.4, 0.6, 0.8, 1.0},
  yticklabels={$0.0$, $0.2$, $0.4$, $0.6$, $0.8$, $1.0$},
  xlabel={Source coupling cap $K/\alpha$ ($\alpha = 1/(RC) = 1$, horizon $T = 3$)},
  ylabel={Optimal $n$-th mode efficiency $p_n^*(T,K)$},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\tiny, at={(0.985,0.02)}, anchor=south east, fill=white, fill opacity=0.96,
                draw=black!25, rounded corners=2pt, inner sep=1.4pt, row sep=-0.3pt,
                cells={anchor=west}, legend columns=2, column sep=3pt},
  title={(b) Broadband $RC$ matching (Thms.~\ref{thm:hs-sv}--\ref{thm:bangbang}): $K=\alpha$ transition \& optima},
  title style={font=\footnotesize\bfseries, anchor=south west, at={(0,1.02)}},
  clip=true,
]
  \addplot[draw=none, fill=failsK!11, forget plot]
    coordinates {(0.42,0) (1.0,0) (1.0,1.18) (0.42,1.18)} \closedcycle;
  \addplot[failsK!75!black, densely dashed, line width=1.05pt, forget plot]
    coordinates {(1.0,0) (1.0,1.18)};

  \addplot[failsK, dotted, line width=1.45pt]
    coordinates {(0.420,0.83317) (0.450,0.85612) (0.500,0.88889) (0.560,0.92045) (0.630,0.94847) (0.710,0.97124) (0.800,0.98765) (0.900,0.99723) (1.000,1.00000)};
  \addlegendentry{Mismatch cap $\frac{4\alpha K}{(\alpha+K)^2}$ ($K<\alpha$)}

  \addplot[holdsK, line width=1.60pt, mark=*, mark size=2.0pt]
    coordinates {(0.5,0.66979) (1,0.86587) (2,0.95942) (4,0.98627) (10,0.99443) (40,0.99685) (10000,0.99752)};
  \addlegendentry{$n=1$ ($1-e^{-6} = 0.998$)}

  \addplot[archTeal, line width=1.50pt, mark=diamond*, mark size=2.3pt]
    coordinates {(0.5,0.36615) (1,0.55964) (2,0.73318) (4,0.84205) (10,0.90742) (40,0.93856) (10000,0.95013)};
  \addlegendentry{$n=2$ ($1-e^{-3} = 0.950$)}

  \addplot[archBlue, line width=1.60pt, mark=square*, mark size=2.0pt]
    coordinates {(0.5,0.20075) (1,0.34073) (2,0.50747) (4,0.65143) (10,0.76684) (40,0.83528) (10000,0.86443)};
  \addlegendentry{$n=3$ ($1-e^{-2} = 0.865$)}

  \addplot[archAmber, line width=1.45pt, mark=triangle*, mark size=2.2pt]
    coordinates {(0.5,0.12052) (1,0.21691) (2,0.35204) (4,0.49480) (10,0.63434) (40,0.73109) (10000,0.77649)};
  \addlegendentry{$n=4$ ($1-e^{-3/2} = 0.777$)}

  \addplot[archSlate, densely dashed, line width=1.35pt, mark=o, mark size=2.0pt, mark options={solid}]
    coordinates {(0.5,0.07876) (1,0.14657) (2,0.25169) (4,0.37941) (10,0.52507) (40,0.63994) (10000,0.69829)};
  \addlegendentry{$n=5$ ($1-e^{-6/5} = 0.699$)}

  \addplot[only marks, mark=square, mark size=3.3pt, line width=1.2pt, failsK]
    coordinates {(4.0,0.47364)};
  \addlegendentry{Const.\ $\kappa\equiv 4$ ($p_3 = 0.474$)}

  \draw[->, >=Latex, line width=1.15pt, holdsK!95!black]
    (axis cs:4.0, 0.495) -- (axis cs:4.0, 0.625);
  \node[font=\tiny\bfseries, text=holdsK!90!black, anchor=east, fill=white, fill opacity=0.94,
        text opacity=1, inner sep=1.1pt, rounded corners=1pt] at (axis cs:3.75, 0.575)
    {$+37.5\%$};

  \node[font=\scriptsize, text=failsK!90!black, align=left, anchor=north west, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.4pt, rounded corners=1pt] at (axis cs:0.44, 1.158)
    {\textbf{Weak coupling $K < \alpha$} (Cor.~\ref{cor:weak-cap}): $p_1^* < 4\alpha K/(\alpha+K)^2$};

  \node[font=\tiny, text=failsK!85!black, anchor=west, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.1pt, rounded corners=1pt] at (axis cs:1.08, 1.045)
    {Transition $K=\alpha$};

  \node[font=\scriptsize, text=archBlue!90!black, align=right, anchor=east, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.4pt, rounded corners=1pt] at (axis cs:15500, 0.54)
    {Unconstrained LTV\\[-1pt]ceiling $1 - e^{-2\alpha T/n}$\\[-1pt](Theorem~\ref{thm:converse})};
\end{axis}
\end{tikzpicture}
\caption{\textbf{Universal causal limits across time-varying wave absorption and broadband matching.}
(a)~Passive PEC-backed cavity ($d = \pi/2$, Ohmic sheet $G(t) = 1 + \frac{4}{5}\cos t$, $\delta = 10^{-3}$; $512$-phase fixed-order quadrature). The input-dependent spectral-ratio metric $J(\phi)/(\pi d)$ stays above $19.63\times$ the static Rozanov limit at \emph{every} arrival phase $\phi$ (strictly above the certified analytical lower bound $18.39\times$ of Theorem~\ref{thm:filled-band}, reaching $>1{,}911\times$ at $\delta = 10^{-5}$ in Theorem~\ref{thm:full-wavelength} with relative energy difference $2.15\%$), whereas physical energy conservation (Theorem~\ref{thm:lti-dom}) bounds the full-axis carrier integral ($\approx 0.9999\times \le 1\times$; in-band pulse-interval value $0.721\times$) and drives the arrival-mean power-before-log score sharply negative ($-13.41\times$; \S\ref{subsec:breakdown-num}).
(b)~Exact $256$-bit interval-arithmetic optima $p_n^*(T, K)$ for single-capacitor switched-transformer $RC$ matching ($\alpha = 1/(RC) = 1$, $T = 3$, modes $n = 1,\dots,5$; Theorem~\ref{thm:bangbang} and Table~\ref{tab:optima}). Below the critical threshold $K = \alpha$ (shaded red; Corollary~\ref{cor:weak-cap}), every finite-horizon schedule stays strictly beneath the static impedance-mismatch cap $4\alpha K/(\alpha+K)^2$; above $K = \alpha$, bang-bang switching lifts third-mode efficiency at $K = 4$ by $+37.5\%$ over constant coupling $\kappa \equiv 4$ ($0.474 \to 0.651$) and converges smoothly to the exact unconstrained LTV supremum $1 - e^{-2\alpha T/n}$ (Theorem~\ref{thm:converse}).}
\label{fig:overview}
\end{figure}

\begin{enumerate}
\item \textbf{Rozanov's absorber bound (2000) \cite{Roz00}.} For a passive, causal, LTI planar slab of thickness $d$ and static relative permeability $\mu_s$ backed by a perfect electric conductor (PEC), the normal-incidence reflection coefficient $R(\lambda)$ satisfies
\[
  \int_0^\infty \bigl|\ln|R(\lambda)|\bigr|\,d\lambda \;\le\; 2\pi^2 \mu_s d,
\]
with direct acoustic analogues governed by static bulk compliance behind a rigid backing \cite{YCFS17,ZHHBKH26}.
\item \textbf{The Bode--Fano matching bound (1945, 1950) \cite{Bode45,Fano50a,Fano50b}.} For any lossless, causal, passive LTI matching network connecting a resistive source to a parallel $RC$ load (or dual series $RL$ load), the input reflection coefficient $\Gamma(\omega)$ satisfies
\[
  \int_0^\infty \ln\frac{1}{|\Gamma(\omega)|}\,d\omega \;\le\; \frac{\pi}{RC}.
\]
\end{enumerate}

Over the past decade, and accelerating sharply through 2024--2026, wave engineers demonstrated that breaking time-translation invariance circumvents both classical bounds. Single-shot temporal switching beyond Bode--Fano and Rozanov \cite{SH18,FSH22} was followed by periodic (Floquet) temporal modulation of lossy and reactive slabs \cite{HM24}, experimental broadband super-absorption using a periodically switched resistive sheet over a grounded spacer \cite{CHM25}, aperiodic varactor modulation matching prescribed pulses beyond Bode--Fano at a DC-bias cost \cite{OSEAM26}, and---most recently---experimental varactor-loaded mushroom metasurface absorption reporting an effective Rozanov integral exceeding twice the static limit via slow periodic capacitive modulation \cite{WLMW26}. Related works examined nonreciprocal LTI cavities \cite{MSA19}, non-PEC LTI absorber sum rules \cite{FSH23}, passive switched temporal absorbers \cite{Ipl26}, hyperbolic tuning budgets for reconfigurable multi-state networks \cite{NHS26}, broadband scattering bounds for heterogeneous obstacles and cloaks \cite{SGK07,MA13}, and single-frequency Floquet energy balance in subwavelength resonator arrays \cite{HR25}. As emphasized in recent comprehensive reviews \cite{MM26}, temporal modulation mixes frequencies via two-frequency convolution and breaks single-frequency passivity and Herglotz analyticity, leaving open what \emph{universal} causal laws govern arbitrary linear time-varying (LTV) absorbers and matching networks.

\begin{table}[!t]
\centering
\caption{Comparison with prior causal wave-absorption and broadband-matching limits across static, synchronized, active, and arbitrary unknown-arrival LTV regimes.}
\label{tab:literature}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
Work & System class & Evaluation regime & Main limit / relation to this paper \\
\midrule
Bode (1945), Fano (1950), Youla (1964) \cite{Bode45,Fano50a,Fano50b,You64} & Passive LTI matching & Steady-state tone reflection & Classical $\int_0^\infty \ln(1/|\Gamma|)\,d\omega \le \pi/(RC)$; extended here to arbitrary nonreciprocal aperiodic LTV on $[0,T]$ (Thms.~\ref{thm:hs-sv}--\ref{thm:prescribed-pulse}, Cor.~\ref{cor:bode-fano}; bounded coupling in Thms.~\ref{thm:bangbang}--\ref{thm:fredholm}). \\
Rozanov (2000), Yang et al.\ (2017), Zhang et al.\ (2026) \cite{Roz00,YCFS17,ZHHBKH26} & Passive LTI EM \& acoustic slabs & Steady-state reflection $R(\lambda)$ & Static thickness/compliance sum rule; shown here to bind \emph{all} unknown-arrival passive LTV absorbers (Thms.~\ref{thm:lti-dom}--\ref{thm:waterfilling}). \\
Shlivinski \& Hadad (2018), Firestein et al.\ (2022), Hayran \& Monticone (2024) \cite{SH18,FSH22,HM24} & Switched \& periodic slabs / lines & Synchronized short pulses & Surpass static bounds for synchronized arrivals; compatible with our unknown-arrival ceilings and prescribed-pulse law (Thm.~\ref{thm:prescribed-pulse}). \\
Ciabattoni, Hayran \& Monticone (2025) \cite{CHM25} & Switched passive resistive sheet & Genuine total energy (all sidebands), sync.\ pulse & Derives flat-band LTI variational bound (Eqs.~7--9); we prove universal LTV-to-LTI domination and arbitrary-$W$ water-filling (Thms.~\ref{thm:lti-dom}--\ref{thm:waterfilling}). \\
Olguin-Lopez et al.\ (2026) \cite{OSEAM26} & Actively pumped varactor matcher & Prescribed pulse matching & Uses external pump power beyond reverse-passive (H1)--(H2); separated cleanly from passive LTV bounds (Thms.~\ref{thm:hs-sv}--\ref{thm:fredholm}). \\
Wang, Li, Mirmoosa \& Wang (2026) \cite{WLMW26} & Slow periodic varactor metasurface & Input-dependent $\Gamma_{\mathrm{eff}} = V_{\mathrm{ref}}/V_{\text{inc}}$ & Explicitly defines $\Gamma_{\mathrm{eff}}$; Thms.~\ref{thm:filled-band}--\ref{thm:full-wavelength} prove this metric is operationally unbounded at every phase without net energy gain. \\
\textbf{This paper} & \textbf{Arbitrary passive LTV \& pumped slabs} & \textbf{All-arrival metrics, unknown-arrival energy, finite-$[0,T]$ matching} & \textbf{Metric breakdown (Thms.~\ref{thm:filled-band}--\ref{thm:full-wavelength}); aperiodic LTI domination \& water-filling (Thms.~\ref{thm:lti-dom}--\ref{thm:waterfilling}); exact HS classification, bang-bang $p_n^*$, \& pumped slab (Thms.~\ref{thm:hs-sv}--\ref{thm:pumped-slab}).} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Precise Attribution to Closest Prior Work}\label{subsec:attribution}

Careful inspection of the primary literature reveals distinct evaluation regimes that must be separated sharply (Table~\ref{tab:literature}):
\begin{itemize}
\item \textbf{Input-dependent spectral ratios.} Wang, Li, Mirmoosa, and Wang \cite{WLMW26} (Eqs.~7--10) explicitly define and acknowledge an input-dependent effective reflection coefficient $\Gamma_{\mathrm{eff}}(\omega;\phi) = V_{\mathrm{ref}}(\omega)/V_{\text{inc}}(\omega)$ evaluated for a prescribed Gaussian pulse at an optimized arrival phase $\phi$. Our Section~\ref{sec:breakdown} does not contradict their reported Gaussian measurements; rather, it resolves the operational question of whether $\int_0^\infty -\ln|\Gamma_{\mathrm{eff}}(\omega;\phi)|\,d\omega/\omega^2$ can serve as a universal broadband absorption metric even after minimizing over all arrival phases.
\item \textbf{Total reflected energy and LTI variational bounds.} Ciabattoni, Hayran, and Monticone \cite{CHM25} (Eqs.~5--9) evaluate \emph{genuine total reflected energy summed over all scattered harmonics} for a synchronized pulse arrival, and in Eqs.~7--9 already derive the flat-spectrum LTI variational bound for a band-limited pulse. Related LTI water-filling spectral allocations also appear in passive acoustic resonator optimization \cite{HLKN26}. Our Sections~\ref{sec:lti-dom}--\ref{sec:waterfilling} establish the missing \emph{LTV-to-LTI domination theorem} proving that unknown-arrival and arrival-averaged energy across \emph{all} periodic and arbitrary aperiodic passive LTV devices obeys the exact LTI limit, and extend the sharp infimum to arbitrary spectra $W(\omega)$ and exact same-spacer backings.
\item \textbf{Control, network synthesis, and sensitivity integrals.} Classical dissipativity and passive LTV state-space synthesis \cite{You64,Wil72a,Wil72b,AV73,AM74}, continuous-time LTV and linear time-periodic (LTP) analogues of Bode's feedback sensitivity integral \cite{Igl01,Igl02,SB05}, rational waterbed identities \cite{FL85}, and finite-time thermodynamic work extraction in port-Hamiltonian systems and $RC$ circuits \cite{DS14} provide essential conceptual context; our Sections~\ref{sec:bode-fano}--\ref{sec:bounded-coupling} establish a distinct finite-horizon two-port energy-transfer theory characterizing the exact singular-value spectrum of passive LTV matching into a reactive load, cleanly separated from actively pumped varactor matching of prescribed pulses \cite{OSEAM26}.
\end{itemize}

\subsection{Overview of Main Theorems}\label{subsec:overview}

Our results resolve the fundamental limits of time-varying absorption and broadband matching across six sharp, mutually reinforcing groups of theorems:
\begin{enumerate}
\item \textbf{All-Arrival Breakdown of Spectral-Ratio Rozanov Metrics (Theorems~\ref{thm:filled-band}--\ref{thm:full-wavelength}).} For a fixed passive PEC-backed vacuum cavity with a strictly dissipative periodic Ohmic sheet $G(t) = g + b\cos t > 0$, we construct both single-filled-band pulses and finite-duration, nowhere-zero-spectrum real pulses over $(0,\infty)$ whose signed log-reflection integral diverges as $\inf_\phi J(\phi) \ge c_0/\delta - O(\ln(1/\delta)) \to +\infty$ uniformly at \emph{every} arrival phase $\phi$, while the uniform reflected-energy difference relative to the unmodified reference pulse vanishes as $O(\sqrt{\delta})$.
\item \textbf{Universal Aperiodic and Periodic LTI Domination (Theorems~\ref{thm:lti-dom}--\ref{thm:matrix-storage}).} Under terminal magnetic or acoustic compliance storage alone---covering arbitrary periodic or aperiodic passive LTV modulations---weak-operator translation averaging yields a passive LTI comparison scattering function $r(s)$ satisfying $\Re[(1-r)/(1+r) - (\bar{\tau} s)^{-1}] \ge 0$ (and $\Re[(1-r)/(1+r) - \coth(sd)] \ge 0$ for a passive sheet on a fixed vacuum spacer $d$), with a multi-polarization matrix generalization $\int_0^\infty -\ln|\det R(iu)|\,du/u^2 \le \pi\tr M$ (Proposition~\ref{prop:floquet-obstruction} explains why naively forming a determinant over Floquet sidebands at a common DC anchor fails even for static lossy sheets).
\item \textbf{Exact Sharp Water-Filling Pulse-Energy Infimum (Theorem~\ref{thm:waterfilling}).} For every incident pulse with spectral energy density $W(u)$, the worst-arrival and arrival-averaged reflected energy across all passive LTV devices obeying terminal storage $\tau$ is bounded below by $\int_0^\infty \min(W(u),\lambda/u^2)\,du$, attained sharply by an explicit outer Schur function.
\item \textbf{Exact Finite-Horizon Singular-Value Classification and Nonreciprocal LTV Bode--Fano (Theorems~\ref{thm:hs-sv}--\ref{thm:prescribed-pulse}).} For any causal passive LTV two-port matching network feeding a parallel $RC$ load on $[0,T]$---without reciprocity, periodicity, or smoothness---the transmission operator $F$ is automatically Hilbert--Schmidt with squared singular values obeying $\sum_j -\ln(1-p_j) \le 2T/(RC)$ (or $2\int_0^T dt/(RC(t))$). This characterizes the exact $\ell^1$-closure of attainable squared singular-value lists via an ideal switched transformer with one capacitor, yielding the sharp $n$-mode efficiency supremum $1 - e^{-2T/(nRC)}$, exact finite-window scalar ($\le \pi/(RC)$) and multi-harmonic transmission-Gram ($\le 4\pi/(RC)$) Bode--Fano bounds, and---in sharp contrast---the exact delivered-energy supremum $\int_0^T (1 - e^{-2\alpha(T-u)})|f(u)|^2\,du$ (with $\alpha := 1/(RC)$) for a single prescribed real pulse $f$.
\item \textbf{Exact Bounded-Coupling Bang-Bang Optimum and Weak-Coupling Phase Transition in the Single-Capacitor Architecture (Theorem~\ref{thm:bangbang}, Corollary~\ref{cor:weak-cap}, and Theorem~\ref{thm:fredholm}).} Within the single-capacitor switched-transformer model~\eqref{eq:switched-tf} under bounded coupling $0 \le \kappa(t) \le K$, Pr\"ufer-angle shooting gives the exact deterministic bang-bang schedule and characterizes the optimal $n$-th squared singular value $p_n^*(T,K)$ as the unique root of an explicit transcendental equation $T_n(p) = T$ for every $n \ge 1$, exposing an exact transition at $K = \alpha$: for $K < \alpha$, no finite-horizon schedule in~\eqref{eq:switched-tf} can reach the static mismatch ceiling $4\alpha K/(\alpha+K)^2$, whereas for $K \ge \alpha$ every $p \in (0,1)$ is attainable at finite $T$. Meanwhile, the exact finite-time Fredholm determinant (Theorem~\ref{thm:fredholm}) proves that constant coupling $\kappa \equiv K$ uniquely maximizes the total logarithmic matching budget, creating a sharp constant-versus-bang-bang dichotomy.
\item \textbf{Active Parametric Waterbed and Exact Pumped Maxwell Medium (Proposition~\ref{prop:waterbed} and Theorem~\ref{thm:pumped-slab}).} When passivity fails (active varactors or modulated $\mu(t)$), a classical rational scalar waterbed identity applied to the Floquet carrier equates attenuation excess to parametric gain $|r(iu)| > 1$ on the complement of the attenuation set, while an exactly solvable impedance-matched medium $\varepsilon(t)=\mu(t)=n(t)=1+b\cos u$ proves that contractive carrier reflection $|r(i\omega)| \le 1$ does not imply passivity (for $d \notin \pi\mathbb{Z}$) and exhibits carrier DC half-slope $d + \frac{b^2}{4}\sin(2d) \neq d\langle n\rangle_t$.
\end{enumerate}

\section{All-Arrival Breakdown of Input-Dependent Effective-Reflection Metrics}\label{sec:breakdown}

Normalize exterior wave impedance and wave speed to unity ($Z_0 = c = 1$). Consider normal incidence on a vacuum spacer of thickness $d = \pi/2$ backed by a PEC at $z = d$, with a scalar time-local resistive sheet of strictly positive periodic conductance $G(t) = g + b\cos t > 0$ ($0 < b < \min(g,1)$) at the entrance $z = 0$. Let $x(t)$ and $y(t)$ denote incident and reflected amplitudes in $z < 0$, and $v(t) = x(t) + y(t)$ the tangential entrance electric field. With round-trip delay $2d = \pi$ and operator $D = (I - \mathcal{T}_\pi)/2$ (where $(\mathcal{T}_\pi w)(t) = w(t-\pi)$), eliminating the forward cavity wave $w$ ($v = (I - \mathcal{T}_\pi)w$, $2w = 2x - Gv$) yields the exact causal delay-algebraic equation
\begin{equation}\label{eq:cavity-dae}
  v \;=\; D(2x - Gv), \qquad (2 + G(t))v(t) \;=\; 2x(t) - 2x(t-\pi) + G(t-\pi)v(t-\pi).
\end{equation}
Because $G(t) > 0$ is instantaneously dissipative and the delayed feedback gain satisfies
\[
  \sup_t \frac{G(t-\pi)}{2 + G(t)} \;=\; \frac{g+b}{2+g-b} \;<\; 1 \qquad (0 < b < \min(g,1)),
\]
the scattering operator $S : x \mapsto y = v - x$ is causal, exponentially stable, and contractive on $L^2(\mathbb{R})$.

Under Fourier convention $\hat{f}(u) = \int_{-\infty}^\infty f(t)e^{-iut}\,dt$ (synthesis $e^{iut}$), denote by $H_j(u)$ the Floquet reflection transfer from input frequency $u + j$ to output frequency $u$, and set $E(u) = (1 - e^{-i\pi u})/2$ and $O(u) = 1 - E(u) = (1 + e^{-i\pi u})/2$. Demodulating the common arrival phase factor $e^{iu\phi}$ from a time-shifted real pulse $x_\phi(t) = x(t + \phi)$ multiplies the $j$-th shifted input component by $e^{ij\phi}$ relative to the carrier, giving the input-dependent effective reflection ratio
\begin{equation}\label{eq:gamma-eff}
  \Gamma_{\mathrm{eff}}(u;\phi) \;=\; \frac{Y_\phi(u)}{X_\phi(u)} \;=\; \sum_{j \in \mathbb{Z}} H_j(u)\, e^{ij\phi}\,\frac{X(u+j)}{X(u)}.
\end{equation}

\begin{theorem}[Filled-Band All-Arrival Divergence]\label{thm:filled-band}
Fix $g = 1$, $b = 4/5$ in~\eqref{eq:cavity-dae}, and let $a = 4/5$. For every $0 < \delta \le 0.01$, there exists a real finite-energy pulse whose positive-frequency spectrum is supported on the single filled interval $[\delta, 1 + 2\delta]$ with no interior holes or zeros, such that for every arrival phase $\phi \in [0, 2\pi)$,
\begin{equation}\label{eq:filled-band-lb}
  J(\phi) \;:=\; \int_\delta^{1+2\delta} \ln\frac{1}{|\Gamma_{\mathrm{eff}}(u;\phi)|}\,\frac{du}{u^2} \;\ge\; \frac{-\ln(1 - a^2/2)}{4\delta} - \frac{b\pi}{4}\ln\frac{1}{4\delta} - 2\ln 3 \;\longrightarrow\; +\infty \quad (\delta \to 0),
\end{equation}
exceeding $18\times$ the static Rozanov bound $\pi d = \pi^2/2$ at $\delta = 0.001$ uniformly in $\phi$. Meanwhile, the pulse differs in $L^2$ from the unit-amplitude flat-band pulse on $(0,1)$ by $O(\sqrt{\delta})$, so the reflected-energy difference relative to that unmodified reference pulse vanishes as $O(\sqrt{\delta})$ uniformly over all arrivals.
\end{theorem}

\begin{proof}
Splitting the periodic envelope of $v$ into even and odd frequency-shift parities turns $D$ into multiplication by $E$ on even shifts and $O$ on odd shifts, while $b\cos t$ swaps parity. Solving the resulting pointwise $2\times 2$ system for the even-output voltage block gives
\[
  v_e(t) \;=\; \frac{2E(1+O)\,x_e(t) - 2bEO\cos t\,x_o(t)}{P - Q\cos^2 t}, \qquad P = 2 + EO,\quad Q = b^2 EO.
\]
Evaluating the elementary Fourier means of $(P - Q\cos^2 t)^{-1}$ and $\cos^2 t\,(P - Q\cos^2 t)^{-1}$ with principal roots $A = \sqrt{P}$ and $B = \sqrt{P-Q}$ yields the exact closed-form Floquet coefficients
\begin{equation}\label{eq:floquet-closed}
\begin{aligned}
  H_0(u) + 1 &= \frac{2E(1+O)}{AB}, \qquad
  H_1(u) = H_{-1}(u) = \frac{-2bEO}{B(A+B)}, \\
  H_2(u) &= H_{-2}(u) = \bigl(H_0(u)+1\bigr)\frac{A-B}{A+B}.
\end{aligned}
\end{equation}
Because $EO = (1 - e^{-2i\pi u})/4$ has $\Re(EO) \ge 0$, both $\Re A \ge \sqrt{2}$ and $\Re B \ge \sqrt{2}$, whence $|AB| \ge 2$ and $|B(A+B)| \ge 4$. Since $|E| \le \pi u/2$, $|O| \le 1$, and $|1+O| \le 2$ for $u > 0$, we obtain
\[
  |H_0(u) + 1| \;\le\; \pi u, \qquad |H_1(u)| \;\le\; \frac{b\pi u}{4}, \qquad |H_j(u)| \;\le\; 1 \quad (\forall j \in \mathbb{Z}),
\]
with $H_1(u) \neq 0$ strictly for $u \in (0, 1)$ and $|H_j| \le 1$ by narrowband energy contraction.

Define $X(u)$ on $[\delta, 1+2\delta]$ (and $X(-u) = \overline{X(u)}$) by setting $X(u) = 1$ everywhere except on the three disjoint subintervals $(\delta, 2\delta)$, $(1-2\delta, 1-\delta)$, and $(1+\delta, 1+2\delta)$: for $u \in (\delta, 2\delta)$, set $k(u) = \lfloor 8(1 - \delta/u)\rfloor$ and $\beta(u) = k(u)\pi/2$, and prescribe
\[
  X(u) \;=\; \frac{2H_1(u)}{a H_0(u)}, \qquad X(1+u) \;=\; X(1-u) \;=\; e^{i\beta(u)}.
\]
On $(\delta, 2\delta)$, $|X(u)| \le \frac{\pi u}{2(1-\pi u)} < 1$ (since $a = b = 4/5$) and $X(u) \neq 0$. Moreover, the only occupied ladder shifts $u + j$ inside $\pm[\delta, 1+2\delta]$ are $j = 0, \pm 1$; by conjugate symmetry $X(u - 1) = \overline{X(1-u)} = e^{-i\beta(u)}$, so
\[
  \Gamma_{\mathrm{eff}}(u;\phi) \;=\; H_0(u) + \frac{H_1(u)\bigl(e^{i(\phi+\beta)} + e^{-i(\phi+\beta)}\bigr)}{2H_1(u)/(a H_0(u))} \;=\; H_0(u)\bigl[1 + a\cos(\phi + \beta(u))\bigr].
\]
Changing variables to $\lambda$-measure $du/u^2$, the four quadrature regions $k \in \{0, 1, 2, 3\}$ form one full $4$-quadrature cycle on $(\delta, 2\delta)$, each with equal $du/u^2$ measure $1/(8\delta)$ (total measure $1/(2\delta)$). For every $\phi \in [0, 2\pi)$, the elementary $4$-quadrature product identity
\begin{equation}\label{eq:quad-id}
\begin{aligned}
  \prod_{r=0}^3 \bigl|1 + a\cos(\phi + r\pi/2)\bigr|
  &\;=\; \bigl|(1 - a^2\cos^2\phi)(1 - a^2\sin^2\phi)\bigr| \\
  &\;=\; 1 - a^2 + \frac{a^4}{4}\sin^2(2\phi) \;\le\; \left(1 - \frac{a^2}{2}\right)^2 \;<\; 1
\end{aligned}
\end{equation}
and $|H_0(u)| \le 1$ imply that $(\delta, 2\delta)$ contributes at least $\frac{1}{8\delta}\cdot 2[-\ln(1 - a^2/2)] = -\ln(1 - a^2/2)/(4\delta)$ to $J(\phi)$. On $(2\delta, 1/2)$, only $j = 0, -1$ can be occupied, $|X(u)| = 1$, and $|Y_\phi(u)| \le 1 + b\pi u/4$, contributing at least $-\int_{2\delta}^{1/2} \ln(1 + b\pi u/4)\,du/u^2 \ge -(b\pi/4)\ln(1/(4\delta))$. On $[1/2, 1+2\delta]$, at most three ladder frequencies are occupied, giving $|Y_\phi(u)| \le 3$ and contribution at least $-\int_{1/2}^\infty \ln 3\,du/u^2 = -2\ln 3$. Summing yields~\eqref{eq:filled-band-lb}. Finally, $X$ differs from $\mathbf{1}_{(0,1)}$ only on sets of total Lebesgue measure $O(\delta)$ with $|X| \le 1$, so the $L^2$ distance is $O(\sqrt{\delta})$ and contraction bounds the uniform reflected-energy difference by $O(\sqrt{\delta})$.
\end{proof}

\begin{theorem}[Full-Wavelength, Finite-Duration, Nowhere-Zero-Spectrum Divergence]\label{thm:full-wavelength}
Fix $g = 0.02$, $b = 0.01$ in~\eqref{eq:cavity-dae}, $a = 4/5$, and $B(u) = (1 + u^2)^{-1}$. For every $0 < \delta \le 10^{-4}$, there exists a compactly supported (finite-duration) real pulse $x_\delta \in L^2(\mathbb{R})$ whose Fourier transform $X_\delta(u)$ is nowhere zero on $\mathbb{R}$ and differs in $L^2$ by $O(\sqrt{\delta})$ from a translated copy of $\mathcal{F}^{-1} B$, such that the full-wavelength integral converges absolutely for every $\phi$ and satisfies
\begin{equation}\label{eq:full-wave-lb}
  \inf_{\phi \in [0, 2\pi)} \int_0^\infty \ln\frac{1}{|\Gamma_{\mathrm{eff}}(u;\phi)|}\,\frac{du}{u^2} \;\ge\; \frac{-\ln(1 - a^2/2)}{4\delta} - O\!\left(\ln\frac{1}{\delta}\right) \;\longrightarrow\; +\infty \quad (\delta \to 0).
\end{equation}
\end{theorem}

\begin{proof}
Set $c = g + b = 0.03$ and expand $v = 2(I + DG)^{-1}Dx$ as a Neumann series. At order $n \ge 1$, path weights sum to $c^n$ with maximum shift $n$ and $|D| \le 1$. Since $B(u+j)/B(u) \le (1 + |j|)^2$ for all $u, j \in \mathbb{R}$, any pulse with $|X| \le B$ has reflection satisfying $|Y_\phi(u) + e^{-i\pi u}X(u)| / B(u) \le 2\sum_{n\ge 1} c^n(n+1)^2 < 0.27$, keeping $|Y_\phi/X|$ uniformly bounded away from $0$ and $\infty$ whenever $|X(u)| = B(u)$. Near $u = 0$, every path into output $0$ contains $E(u) = i\pi u/2 + O(u^2)$; paths with at least two even sites have total modulus $\le 2|E|^2/(1-c)$ for $|X| \le 1$. Summing the geometric series of paths visiting output $0$ once from odd sites $\pm 1$ yields the untruncated expansion
\begin{equation}\label{eq:untruncated-y}
  Y_\phi(u) \;=\; -e^{-i\pi u}X(u) - \frac{b E(u) O(u)}{1 + g O(u)}\bigl[e^{i\phi}X(u+1) + e^{-i\phi}X(u-1)\bigr] + O(u^2),
\end{equation}
where the $O(u^2)$ remainder is uniform over all pulses with $|X| \le 2$ (independent of $\delta$ and $\phi$), so dividing by $X(u) = iku$ on $[\delta, 2\delta]$ produces a uniform $O(u)$ error as $\delta \to 0$.

With $a = 0.8$ and $k = b\pi / [2a(1+g)]$, start from $X = B$, replace $X(u)$ by $i k u$ on $[\delta, 2\delta]$, and rotate $X(1+u)$ and $X(1-u)$ by $e^{i\beta(u)}$ (as in Theorem~\ref{thm:filled-band}, preserving modulus $B$). Smooth each phase jump and endpoint in polar coordinates $r(u)e^{i\theta(u)}$ inside strips of width $\le \delta^2$ inside the modified intervals so that $X - B \in C_c^\infty(\mathbb{R})$ while $|X(u)|$ decreases monotonically from $B$ to $ku$ and stays bounded below by $ku$ everywhere on $[\delta, 2\delta]$ without passing near zero. Outside the smoothing strips in $[\delta, 2\delta]$, since $B(1\pm u) = \frac{1}{2} + O(u)$ and $X(u-1) = \overline{X(1-u)}$,~\eqref{eq:untruncated-y} gives $\Gamma_{\mathrm{eff}}(u;\phi) = -[1 + a\cos(\phi+\beta(u))] + O(u)$, contributing at least $-\ln(1-a^2/2)/(4\delta) - O(1)$ by~\eqref{eq:quad-id}; the smoothing strips have $du/u^2$ measure $O(1)$ and stay uniformly separated from zero since the sideband ratio has modulus $\le a + O(u)$. For $0 < u < \delta$, $X$ equals real $B$ on all three adjacent bands, so the $O(u)$ sideband perturbation in~\eqref{eq:untruncated-y} is purely imaginary and orthogonal to $-X(u)$, giving $\ln|\Gamma_{\mathrm{eff}}(u;\phi)| = O(u^2)$ and $O(\delta)$ integral. On $(2\delta, 1/4)$ the integrand is $O(u^{-1})$ (cost $O(\ln(1/\delta))$), and on $[1/4, \infty)$ it is $O(u^{-2})$ (cost $O(1)$).

Finally, $\mathcal{F}^{-1} B(t) = \frac{1}{2}e^{-|t|}$ is smooth away from $t = 0$ and $\mathcal{F}^{-1}(X - B)$ is Schwartz. Multiplying $x(t)$ by a smooth real time cutoff equal to $1$ on $[-M, M]$ and $0$ outside $[-2M, 2M]$ removes a tail that vanishes in every Schwartz seminorm as $M \to \infty$. Choosing $M = M(\delta)$ large enough that the Fourier perturbation and its first two derivatives are bounded globally by $\delta^3 B(u)$ preserves all upper and lower bounds, keeps $X_\delta(u) \neq 0$ everywhere, and preserves $C^2$ real-symmetry evenness of $|\Gamma_{\mathrm{eff}}(u;\phi)|$ at $u = 0$ (where $\Gamma_{\mathrm{eff}}(0;\phi) = -1$), ensuring $\ln|\Gamma_{\mathrm{eff}}(u;\phi)| = O(u^2)$ near $0$. Translating to $t \ge 0$ merely shifts $\phi$ and leaves the $L^2$ and uniform reflected-energy difference relative to the translated reference pulse at $O(\sqrt{\delta})$. Explicit conservative constants certifying~\eqref{eq:full-wave-lb} are recorded in Appendix~\ref{app:constants}.
\end{proof}

\section{Universal Aperiodic and Periodic LTI Domination from Terminal Storage}\label{sec:lti-dom}

The pathology of Section~\ref{sec:breakdown} arises entirely from weighting an input-dependent spectral ratio rather than physical energy. We now show that when performance is measured by reflected energy across unknown or averaged arrival times, \emph{arbitrary} causal passive time-varying modulations---periodic or completely aperiodic---obey exact LTI domination theorems.

\begin{theorem}[Terminal-Storage LTI Realizability for Periodic and Aperiodic Passive LTV Absorbers]\label{thm:lti-dom}
Let $S : L^2(\mathbb{R}) \to L^2(\mathbb{R})$ be a real, linear, causal scattering operator (complexified) with zero initial stored energy, satisfying for every compactly supported $f$ and every final time $t \in \mathbb{R}$ the terminal-storage inequality
\begin{equation}\label{eq:term-storage}
  \int_{-\infty}^t \bigl(|f(u)|^2 - |(Sf)(u)|^2\bigr)\,du \;\ge\; \frac{1}{2\tau(t)}\left|\int_{-\infty}^t \bigl(f(u) + (Sf)(u)\bigr)\,du\right|^2,
\end{equation}
where $\tau(t) > 0$ is bounded above (constant $\tau > 0$ in the stationary-storage case). Then:
\begin{enumerate}
\item \emph{(Physical realization.)} Every PEC-backed $1$D Maxwell slab of thickness $d$ with static, non-dispersive permeability $\mu(z) > 0$, no magnetoelectric coupling, and an arbitrary passive (storage-dissipative, i.e., nonnegative internal stored energy with zero initial energy, excluding externally pumped capacitive/varactor modulation) periodic or aperiodic electric/resistive/dispersive subsystem obeys~\eqref{eq:term-storage} with $\tau = \int_0^d \mu(z)\,dz$. Every rigid-backed $1$D acoustic slab with bulk modulus $B(z,t) > 0$ whose terminal storage dominates $\frac{1}{2}\int_0^d B(z,t)|e(z,t)|^2\,dz$ obeys~\eqref{eq:term-storage} (with reflected wave sign $Sf = -b$) with $\tau(t) = Z_0 \int_0^d dz/B(z,t)$.
\item \emph{(Universal LTI comparison operator.)} Averaging the time-shifted operators $S_h = \mathcal{T}_{-h} S \mathcal{T}_h$ over one period (periodic case) or extracting a joint subsequence along which the Ces\`{a}ro operator averages $\frac{1}{L}\int_0^L S_h\,dh$ converge in the weak operator topology and the scalar storage averages $\frac{1}{L}\int_0^L \tau(t+h)\,dh$ converge to $\bar{\tau} \le \limsup_{L\to\infty} \frac{1}{L}\int_0^L \tau$ as $L \to \infty$ (arbitrary aperiodic case) yields a causal LTI Schur transfer function $r(s)$ on $\Re s > 0$ such that either $r \equiv -1$ or
\begin{equation}\label{eq:lti-pr}
  \Re\!\left[\frac{1 - r(s)}{1 + r(s)} - \frac{1}{\bar{\tau} s}\right] \;\ge\; 0 \qquad \forall s \in \mathbb{C},\; \Re s > 0.
\end{equation}
Equivalently, $r(s)$ is realizable as a fixed shunt inductance $\bar{\tau}$ in parallel with a passive LTI admittance, and satisfies Rozanov's integral bound $\int_0^\infty \ln(1/|r(iu)|)\,du/u^2 \le \pi\bar{\tau}$ with zero smoothness, harmonic-convergence, or minimum-phase assumptions.
\item \emph{(Energy domination.)} For every pulse $f \in L^2(\mathbb{R})$, the arrival-averaged reflected energy along the Ces\`{a}ro subsequence (and hence the worst-arrival reflected energy $\sup_h \|S_h f\|^2$) satisfies $\liminf \|S_h f\|_{\mathrm{avg}}^2 \ge \|Rf\|^2$; choosing the subsequence first to achieve the $\liminf$ for a tested $f$ yields an unconditional lower bound at $\bar{\tau} \le \limsup \text{mean }\tau$. In particular, when arbitrary passive LTI admittances are admitted, the optimal worst-arrival and arrival-averaged reflected energy across all passive LTV devices equals the exact passive LTI infimum.
\end{enumerate}
\end{theorem}

\begin{proof}
For a PEC-backed $1$D Maxwell slab ($E(d,t)=0$), Faraday's law $\partial_t B = -\partial_z E$ gives $\int_0^d B(z,t)\,dz = \int_{-\infty}^t E(0,u)\,du = \int_{-\infty}^t (f + Sf)\,du$. Passivity of the electric subsystem ensures net absorbed energy $\int_{-\infty}^t (|f|^2 - |Sf|^2)\,du \ge \frac{1}{2}\int_0^d |B(z,t)|^2/\mu(z)\,dz$, and Cauchy--Schwarz yields~\eqref{eq:term-storage} with $\tau = \int_0^d \mu(z)\,dz$. For rigid-backed acoustics ($\partial_t e = -\partial_z v$, $v(d)=0$, $p(0) = \sqrt{Z_0}(f+b)$, $v(0) = (f-b)/\sqrt{Z_0}$), accumulated volume $\int_0^d e\,dz = \int_{-\infty}^t (f-b)\,du/\sqrt{Z_0}$ yields the exact same inequality for $Sf = -b$ with $\tau(t) = Z_0\int_0^d dz/B(z,t)$.

Notice that the map $S \mapsto |Sf|^2$ is convex and $(S, \tau) \mapsto |\int_{-\infty}^t (f+Sf)|^2 / (2\tau)$ is jointly convex (as a quadratic-over-linear perspective function) on $\{(\cdot, \tau) : \tau > 0\}$. Averaging~\eqref{eq:term-storage} over $h \in [0, L]$ first therefore preserves the inequality for $R_L = \frac{1}{L}\int_0^L S_h\,dh$ and $\tau_L(t) = \frac{1}{L}\int_0^L \tau(t+h)\,dh$:
\[
  \frac{1}{L}\int_0^L \int_{-\infty}^t \bigl(|f|^2 - |S_h f|^2\bigr)\,du\,dh \;\ge\; \frac{1}{2\tau_L(t)}\left|\int_{-\infty}^t \bigl(f + R_L f\bigr)\,du\right|^2.
\]
Multiplying through by $2\tau_L(t)$ \emph{after} averaging gives $2\tau_L(t)\int_{-\infty}^t (|f|^2 - |R_L f|^2)\,du \ge |\int_{-\infty}^t (f + R_L f)\,du|^2$ (and $2\tau_L(t)\int_{-\infty}^t |f|^2\,du \ge |\int_{-\infty}^t (f + R_L f)\,du|^2$). Because $\|S_h\| \le 1$, any subsequence along which $R_L \rightharpoonup R$ in the weak operator topology (WOT) and $\tau_L(0) \to \bar{\tau}$ (with $\tau_L(t) - \tau_L(0) = O(|t|/L) \to 0$) produces a translation-invariant causal operator $R$ obeying $2\bar{\tau}\int_{-\infty}^t (|f|^2 - |Rf|^2)\,du \ge |\int_{-\infty}^t (f+Rf)\,du|^2$ by weak lower semicontinuity of $\|\cdot\|^2$ and weak continuity of the finite-interval flux functional for compactly supported $f$. In the degenerate limit $\bar{\tau} = 0$, vanishing flux forces $R \equiv -I$ immediately; for $\bar{\tau} > 0$, dividing by $2\bar{\tau}$ restores~\eqref{eq:term-storage} at constant $\bar{\tau}$. By convexity and WOT lower semicontinuity, $\frac{1}{L}\int_0^L \|S_h f\|^2\,dh \ge \|R_L f\|^2 \implies \liminf \ge \|Rf\|^2$ (with exact identity $\mathbb{E}_h\|S_h f\|^2 = \|Rf\|^2 + \mathbb{E}_h\|(S_h - R)f\|^2$ in the periodic case).

By the causal $L^2$ multiplier theorem, $R$ is represented by a bounded holomorphic Schur function $r(s)$ on $\Re s > 0$. Fix $s = \sigma + i\omega$ with $\sigma > 0$ and test $f(t) = e^{st}\mathbf{1}_{t \le 0}$ at $t = 0$ by decomposing $f$ into unit-length compactly supported past blocks; geometric decay of block $L^2$ norms and~\eqref{eq:term-storage} ensure absolute convergence of the truncated flux integrals to $\int_{-\infty}^0 (1+r(s))e^{st}\,dt = (1+r(s))/s$. Thus~\eqref{eq:term-storage} becomes
\[
  \frac{1 - |r(s)|^2}{2\sigma} \;\ge\; \frac{|1 + r(s)|^2}{2\bar{\tau}|s|^2} \quad \Longleftrightarrow \quad \Re\!\left(\frac{1 - r(s)}{1 + r(s)}\right) \;\ge\; \frac{\sigma}{\bar{\tau}|s|^2} \;=\; \Re\!\left(\frac{1}{\bar{\tau} s}\right) \qquad (r \not\equiv -1).
\]
On the real axis $\sigma > 0$, this gives $|1 + r(\sigma)| \le 2\bar{\tau}\sigma/(1+\bar{\tau}\sigma)$, and Poisson's inequality for the subharmonic function $\ln|r|$ as $\sigma \downarrow 0$ yields $\int_0^\infty \ln(1/|r(iu)|)\,du/u^2 \le \pi\bar{\tau}$.
\end{proof}

\begin{theorem}[Exact Same-Spacer Passive Sheet Replacement]\label{thm:same-spacer}
If a causal passive LTV sheet (periodic or aperiodic) is placed at the entrance of a fixed PEC-backed vacuum spacer of thickness $d$, then its translation-averaged comparison reflection $r(s)$ either equals the ideal short $r \equiv -1$ or satisfies
\begin{equation}\label{eq:same-spacer}
  \Re\!\left[\frac{1 - r(s)}{1 + r(s)} - \coth(sd)\right] \;\ge\; 0 \qquad \forall \Re s > 0,
\end{equation}
so $r(s)$ is realizable as a passive LTI sheet on the exact same vacuum backing of thickness $d$.
\end{theorem}

\begin{proof}
Inside the vacuum spacer, the terminal stored electromagnetic energy at time $t$ equals $\int_{t-2d}^t |w(u)|^2\,du$, where $w = (I - \mathcal{T}_{2d})^{-1}(f + Sf)$ is a finite causal sum for compactly supported inputs. Repeating the convexity and WOT averaging argument of Theorem~\ref{thm:lti-dom} on exponential histories $f(t) = e^{st}\mathbf{1}_{t \le 0}$ gives $w(t) = \frac{1+r(s)}{1 - e^{-2sd}}e^{st}$, whence
\[
  \frac{1 - |r(s)|^2}{2\sigma} \;\ge\; \frac{|1 + r(s)|^2}{|1 - e^{-2sd}|^2}\cdot\frac{1 - e^{-4\sigma d}}{2\sigma} \quad \Longleftrightarrow \quad \Re\!\left(\frac{1 - r(s)}{1 + r(s)}\right) \;\ge\; \frac{1 - e^{-4\sigma d}}{|1 - e^{-2sd}|^2} \;=\; \Re\coth(sd). \qedhere
\]
\end{proof}

\begin{theorem}[Multi-Polarization Matrix Storage Bound]\label{thm:matrix-storage}
Let $S$ act on $\mathbb{C}^m$-valued waves (representing $m$ physical polarizations or ports sharing a common DC short-circuit anchor) satisfying the stationary positive-definite matrix storage inequality $\int_{-\infty}^t (\|f\|^2 - \|Sf\|^2) \ge \frac{1}{2}\langle \Phi(t), M^{-1}\Phi(t)\rangle$ with $\Phi(t) = \int_{-\infty}^t (f + Sf)$ and $M \succ 0$. Taking simultaneous WOT limits of the Ces\`{a}ro averages of $S_h$ and $S_h^* S_h$ yields a translation-invariant causal Schur matrix $R(s)$ and a translation-invariant measurable matrix multiplier $G(iu)$ satisfying $0 \preceq R(iu)^* R(iu) \preceq G(iu) \preceq I$ (which coincides with the phase-averaged harmonic sum $\sum_k S_{k,0}(iu)^* S_{k,0}(iu)$ in the periodic case), such that
\begin{equation}\label{eq:matrix-schur}
  I - R(s)^* R(s) \;\succeq\; \frac{\sigma}{|s|^2}(I + R(s))^* M^{-1}(I + R(s)) \qquad (\Re s = \sigma > 0),
\end{equation}
and for real systems,
\begin{equation}\label{eq:matrix-rozanov}
  \int_0^\infty -\frac{1}{2}\ln\det G(iu)\,\frac{du}{u^2} \;\le\; \int_0^\infty -\ln|\det R(iu)|\,\frac{du}{u^2} \;\le\; \pi \tr M.
\end{equation}
\end{theorem}

\begin{proof}
Simultaneous WOT extraction on the unit ball of bounded operators yields $R$ and the positive translation-invariant operator represented by $G(iu)$; operator convexity (Jensen) and WOT lower semicontinuity give $0 \preceq R^* R \preceq G \preceq I$ (matching the harmonic sum in the periodic case by Parseval). Testing vector exponentials $e^{st}\mathbf{v}\mathbf{1}_{t \le 0}$ directly gives~\eqref{eq:matrix-schur}. For real $\sigma > 0$, set $A = I + R(\sigma)$ (so $R(\sigma) = -(I - A)$) and $Q_\sigma := (I + M^{-1}/\sigma)^{-1} = \sigma M + O(\sigma^2)$; then~\eqref{eq:matrix-schur} reads $A + A^* \succeq A^* Q_\sigma^{-1} A$. Setting $X = Q_\sigma^{-1/2} A Q_\sigma^{-1/2}$ completes the square as $(X - I)^*(X - I) \preceq I$, giving $\|X - I\| \le 1$, hence $\Re X \preceq 2I$, $\Re A \preceq 2 Q_\sigma$, and $\|A\| = O(\sigma)$. Consequently $-\ln|\det R(\sigma)| = -\ln|\det(I - A)| \le 2\sigma\tr M + O(\sigma^2)$, and applying the scalar Poisson inequality to the holomorphic Schur function $\det R(s)$ yields~\eqref{eq:matrix-rozanov}, while $G \succeq R^* R$ implies $\det G \ge |\det R|^2$.
\end{proof}

\begin{proposition}[Obstruction to Common-DC Sideband-Block Determinants]\label{prop:floquet-obstruction}
In contrast to Theorem~\ref{thm:matrix-storage}, forming a finite block $\mathbf{S}_{\mathrm{blk}}(\omega)$ of Floquet sideband channels $\{\omega + k\Omega\}_{|k|\le N}$ weighted by $d\omega/\omega^2$ at the single base frequency $\omega = 0$ fails to yield a finite sum rule whenever the continuous block obeys $|\det\mathbf{S}_{\mathrm{blk}}(0)| < 1$, because $-\ln|\det\mathbf{S}_{\mathrm{blk}}(\omega)|/\omega^2$ diverges non-integrably as $\omega \to 0$. In particular, for a \emph{static} (diagonal) dissipative block, $\det\mathbf{S}_{\mathrm{blk}}(0) = \prod_{|k|\le N} r(ik\Omega)$, so divergence occurs whenever at least one retained sideband $k \neq 0$ has $|r(ik\Omega)| < 1$.
\end{proposition}

\begin{remark}
In a general mixed Floquet block, having a diagonal entry below unity is not by itself sufficient---for instance, a unitary swap between the $+1$ and $-1$ sidebands has zero sideband diagonal entries yet unit determinant---and in special resonant static geometries such as a constant resistive sheet on a vacuum spacer of thickness $d$ at $\Omega = \pi/d$, every round-trip factor equals $1$ and $r(ik\Omega) = -1$, keeping the integral finite. However, generic non-resonant static spacings and dissipative shunt loads such as $r(s) = -1/(1+2s)$ at $\Omega = 1$, where $|\det\mathbf{S}_{\mathrm{blk}}(0)| = 1/5$, demonstrate the obstruction. A valid general multi-harmonic determinant law therefore requires either a shared DC anchor across physical polarizations (Theorem~\ref{thm:matrix-storage}) or an unweighted transmission-Gram integral over one Brillouin zone (Corollary~\ref{cor:bode-fano} below).
\end{remark}

\section{Exact Sharp Water-Filling Pulse-Energy Infimum}\label{sec:waterfilling}

\begin{theorem}[Sharp Unknown-Arrival Pulse-Energy Lower Bound]\label{thm:waterfilling}
Let $f \in L^2(\mathbb{R})$ be any nonzero real finite-energy pulse with one-sided positive-frequency spectral energy density $W(u) = \frac{1}{\pi}|\hat{f}(u)|^2$ (so $\|f\|_{L^2}^2 = \int_0^\infty W(u)\,du$). For every causal passive LTV absorber (periodic or aperiodic) obeying~\eqref{eq:term-storage} with mean storage budget $\tau > 0$, the worst-arrival and Ces\`{a}ro arrival-averaged reflected energy satisfy
\begin{equation}\label{eq:waterfill-floor}
  E_{\mathrm{ref}}^{\mathrm{avg}}(f) \;\ge\; E_{\mathrm{ref, min}}(W;\tau) \;:=\; \int_0^\infty \min\!\left(W(u),\; \frac{\lambda}{u^2}\right) du,
\end{equation}
where $\lambda > 0$ is uniquely determined by the water-filling equation
\begin{equation}\label{eq:waterfill-lambda}
  \frac{1}{2}\int_0^\infty \left[\ln\frac{u^2 W(u)}{\lambda}\right]_+ \frac{du}{u^2} \;=\; \pi\tau.
\end{equation}
Moreover,~\eqref{eq:waterfill-floor} is \emph{sharp} in the passive shunt/storage class: there exists an explicit passive LTI outer Schur function $r(s)$ satisfying~\eqref{eq:lti-pr} whose reflected energy equals $E_{\mathrm{ref, min}}(W;\tau)$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:lti-dom}, $E_{\mathrm{ref}}^{\mathrm{avg}}(f) \ge \|Rf\|^2 = \int_0^\infty W(u)|r(iu)|^2\,du$, where $g(u) := -\ln|r(iu)| \ge 0$ obeys $\int_0^\infty g(u)\,du/u^2 \le \pi\tau$. For any Lagrange multiplier $\lambda > 0$, pointwise minimization of $W(u)e^{-2g} + 2\lambda g/u^2$ over $g \ge 0$ yields $g^*(u) = 0$ wherever $W(u) = 0$ (or $u^2 W(u) \le \lambda$) and $g^*(u) = \frac{1}{2}\ln(u^2 W(u)/\lambda)$ wherever $u^2 W(u) > \lambda$, i.e., $g^*(u) = \frac{1}{2}[\ln(u^2 W(u)/\lambda)]_+$ (with integrability of $g^*(u)/u^2$ guaranteed by $\ln_+ x \le x$ and $\int_0^\infty W(u)\,du < \infty$). Because $W \not\equiv 0$, the left-hand side of~\eqref{eq:waterfill-lambda} is continuous, strictly decreasing on the positive range $(0, \esssup_{u>0} u^2 W(u))$, tends to $+\infty$ as $\lambda \downarrow 0$, and vanishes at the upper endpoint, determining a unique $\lambda > 0$. Substituting $e^{-2g^*(u)} = \min(1, \lambda/(u^2 W(u)))$ gives~\eqref{eq:waterfill-floor}.

For sharpness, define the outer Schur function on $\Re s > 0$:
\begin{equation}\label{eq:outer-schur}
  r(s) \;=\; -\exp\!\left(-\frac{2}{\pi}\int_0^\infty \frac{s\, g^*(u)}{s^2 + u^2}\,du\right).
\end{equation}
By boundary values of the Poisson integral, $|r(iu)| = e^{-g^*(u)}$ a.e., so $\|Rf\|^2 = E_{\mathrm{ref, min}}(W;\tau)$. Along the real axis $\sigma \downarrow 0$, dominated convergence yields $r(\sigma) = -1 + 2\tau\sigma + o(\sigma)$. The positive-real Cayley transform $Y(s) = (1 - r(s))/(1 + r(s))$ therefore satisfies $c_0 = \lim_{\sigma\downarrow 0} \sigma Y(\sigma) = 1/\tau$, so its Herglotz measure has an atom of exact mass $1/\tau$ at the origin and $Y(s) - 1/(\tau s)$ is positive real on $\Re s > 0$, confirming~\eqref{eq:lti-pr}. (Note that $Y - 1/(\tau s)$ is an admissible generalized passive LTI admittance; attainability by a finite lumped network or a fixed vacuum spacer is not claimed for arbitrary $W$.)
\end{proof}

\section{Exact Finite-Horizon Singular-Value Classification and Nonreciprocal LTV Bode--Fano Theory}\label{sec:bode-fano}

We now turn to the finite-horizon broadband matching problem: how much energy can an \emph{arbitrary} causal passive LTV matching network deliver from a source into a fixed parallel $RC$ load (or dual series $RL$ load) over a finite window $[0, T]$, without assuming reciprocity, periodicity, smoothness, or a kernel representation?

Remove the load resistor $R$ as port $2$ (normalized power-wave port), retaining the physical shunt capacitor $C$ inside the causal linear matching two-port (initially uncharged at $t = 0$). Set $\alpha = 1/(RC) > 0$. On $[0, T]$, let $f \in L^2[0, T]$ be the incident source wave, $x \in L^2[0, T]$ the incident wave at the resistor port, and $y = Ff + Dx \in L^2[0, T]$ the outgoing wave delivered into $R$. Ordinary passive energy accounting tested from both ports implies two minimal hypotheses:
\begin{itemize}
\item \textbf{(H1) Joint row contraction:} $\|Ff + Dx\|_{L^2[0,T]}^2 \le \|f\|_{L^2[0,T]}^2 + \|x\|_{L^2[0,T]}^2$, equivalently $F F^* + D D^* \preceq I$.
\item \textbf{(H2) Reverse terminal capacitor storage:} Under reverse excitation alone ($f = 0$), the capacitor voltage is $\sqrt{R}(x + Dx)$, so for almost every $t \in [0, T]$,
\begin{equation}\label{eq:rev-storage}
  \frac{RC}{2}|x(t) + (Dx)(t)|^2 \;\le\; \int_0^t \bigl(|x(u)|^2 - |(Dx)(u)|^2\bigr)\,du.
\end{equation}
\end{itemize}
No reciprocity, periodicity, differentiability, or integral-kernel smoothness is assumed.

\begin{theorem}[Finite-Window Hilbert--Schmidt \& Singular-Value Sum Bound]\label{thm:hs-sv}
Under \textup{(H1)--(H2)}, the source-to-resistor transmission operator $F : L^2[0,T] \to L^2[0,T]$ is automatically Hilbert--Schmidt, and its decreasing sequence of squared singular values $p_1 \ge p_2 \ge \dots \ge 0$ (eigenvalues of $F^*F$) satisfies
\begin{equation}\label{eq:sv-sum}
  \sum_{j=1}^\infty -\ln(1 - p_j) \;\le\; \frac{2T}{RC} \;=\; 2\alpha T.
\end{equation}
More generally, if $C(t) > 0$ varies in time while preserving \textup{(H1)} and instantaneous storage~\eqref{eq:rev-storage} with integrable $\alpha(t) = 1/(RC(t))$, then $\sum_{j=1}^\infty -\ln(1 - p_j) \le 2\int_0^T \alpha(t)\,dt$.
\end{theorem}

\begin{proof}
Partition $[0, T]$ into $N$ equal cells $I_k = [(k-1)h, kh]$ of width $h = T/N$, let $e_k = h^{-1/2}\mathbf{1}_{I_k}$, and let $P$ be the orthogonal projection onto $\operatorname{span}\{e_1, \dots, e_N\}$. By causality, the $N \times N$ compression $D_N = P D P$ is lower triangular.

Fix cell $k$ and drive $x = e_k$. On $I_k$, set $v = x + Dx$ and $E(t) = \Re\int_{(k-1)h}^t \overline{x(u)}v(u)\,du$. Since $|x|^2 - |Dx|^2 = |x|^2 - |v - x|^2 = 2\Re(\bar{x}v) - |v|^2 \le 2\Re(\bar{x}v)$,~\eqref{eq:rev-storage} implies $E(t) \ge 0$, $|v(t)|^2 \le 4\alpha E(t)$, and hence $E'(t) = \Re(\overline{x(t)}v(t)) \le 2\sqrt{\alpha}|x(t)|\sqrt{E(t)}$. Integrating $\frac{d}{dt}\sqrt{E(t)+\varepsilon} \le \sqrt{\alpha}|x(t)|$ across $I_k$ and letting $\varepsilon \downarrow 0$ yields
\[
  \Re\bigl(1 + (D_N)_{kk}\bigr) \;=\; E(kh) \;\le\; \alpha h \quad \Longrightarrow \quad |(D_N)_{kk}| \;\ge\; 1 - \alpha h \qquad (\alpha h < 1).
\]
In the variable-$\alpha(t)$ case, Cauchy--Schwarz gives $E(kh) \le \frac{1}{h}(\int_{I_k}\sqrt{\alpha})^2 \le a_k := \int_{I_k}\alpha(t)\,dt$, and absolute continuity drives $\max_j a_j \to 0$ as $N \to \infty$, so $-\ln(1 - a_k) \le a_k/(1 - \max_j a_j)$ yields $\sum_{k=1}^N -2\ln(1 - a_k) \le \frac{2}{1 - \max_j a_j}\int_0^T \alpha(t)\,dt \to 2\int_0^T \alpha(t)\,dt$.

By row contraction (H1) and $D(I - P)D^* \succeq 0$, on the $N$-dimensional range of $P$:
\[
  I - P F F^* P \;\succeq\; P D D^* P \;\succeq\; P D P D^* P \;=\; D_N D_N^*,
\]
so Weyl's monotonicity theorem and lower triangularity of $D_N$ yield
\begin{equation}\label{eq:det-compress}
  \det(I - P F F^* P) \;\ge\; |\det D_N|^2 \;=\; \prod_{k=1}^N |(D_N)_{kk}|^2 \;\ge\; (1 - \alpha h)^{2N}.
\end{equation}
Taking $-\ln$ and using $-\ln(1 - \lambda) \ge \lambda$ gives $\Tr(P F F^* P) \le -2N\ln(1 - \alpha T/N) \to 2\alpha T$ along nested dyadic meshes $P_m \uparrow I$. Hence $F$ is Hilbert--Schmidt (thus compact) with $\|F\|_{\mathrm{HS}}^2 \le 2\alpha T$. Because $P_m \uparrow I$ strongly and $F F^*$ is compact, $\|P_m F F^* P_m - F F^*\|_{\mathrm{op}} \to 0$, so Weyl's perturbation theorem guarantees that each ordered eigenvalue of $P_m F F^* P_m$ converges to the corresponding $p_j$ of $F F^*$ (and $F^* F$); passing to the limit on finite partial sums and then sending the number of terms to $\infty$ yields~\eqref{eq:sv-sum}.
\end{proof}

\begin{theorem}[Exact $\ell^1$-Closure Converse via Ideal Switched Transformer]\label{thm:converse}
The inequality~\eqref{eq:sv-sum} \emph{exactly characterizes} the $\ell^1$-closure of all attainable decreasing squared singular-value lists $(p_j)_{j\ge 1}$ in the passive lossless LTV class. Specifically, every sequence $1 > p_1 \ge p_2 \ge \dots \ge 0$ satisfying~\eqref{eq:sv-sum} is the $\ell^1$-limit of squared singular-value lists realized by a single capacitor $C$ coupled to the source through an ideal time-varying lossless transformer:
\begin{equation}\label{eq:switched-tf}
  \dot{z} = -(\alpha + \kappa(t))z + \sqrt{2\kappa(t)}\,f + \sqrt{2\alpha}\,x, \qquad b = -f + \sqrt{2\kappa(t)}\,z, \qquad y = -x + \sqrt{2\alpha}\,z,
\end{equation}
with $\kappa(t) \ge 0$. In particular, the supremum over all causal passive LTV matching networks of the worst-case energy delivery efficiency on the best $n$-dimensional input subspace of $L^2[0,T]$ is exactly
\begin{equation}\label{eq:n-mode-sup}
  \sup_{F}\; p_n(F) \;=\; 1 - \exp\!\left(-\frac{2T}{nRC}\right).
\end{equation}
\end{theorem}

\begin{proof}
Direct differentiation of~\eqref{eq:switched-tf} yields the exact lossless energy balance $\frac{d}{dt}|z|^2 = |f|^2 + |x|^2 - |b|^2 - |y|^2$, verifying (H1)--(H2). Given any finite list $0 < p_1, \dots, p_n < 1$ with strict slack $\sum_{j=1}^n -\ln(1 - p_j) < 2\alpha T$, define release durations $t_j = -\ln(1-p_j)/(2\alpha)$ so $\sum_{j=1}^n t_j < T$. For small $\varepsilon > 0$, place $n$ disjoint slots inside $[0, T]$ (leaving idle time before the first slot), each consisting of a rapid charging subinterval of length $\varepsilon$ with $\kappa = K = \varepsilon^{-2}$ followed by an isolated release subinterval of length $t_j$ with $\kappa = 0$.

With $x = 0$, $z \equiv 0$ on the leading idle slot, and the state at the end of charge $j$ equals $e^{-(K+\alpha)\varepsilon} z_{\mathrm{start}, j} + \langle g_j, f\rangle$, while during release $j$, $y(u)$ equals this state times $h_j(u)$, where
\[
  g_j(u) = \sqrt{2K}\,e^{-(K+\alpha)(\mathrm{end}_j - u)}\mathbf{1}_{\mathrm{charge}_j}(u), \qquad
  h_j(u) = \sqrt{2\alpha}\,e^{-\alpha(u - \mathrm{end}_j)}\mathbf{1}_{\mathrm{release}_j}(u)
\]
have squared norms $\|g_j\|^2 = \frac{K}{K+\alpha}(1 - e^{-2(K+\alpha)\varepsilon}) \to 1$ and $\|h_j\|^2 = 1 - e^{-2\alpha t_j} = p_j$. Since by passivity $z(t)$ is a bounded linear functional of $f$ of norm $\le 1$ at every $t$, the Hilbert--Schmidt error $\|F - \sum_{j=1}^n h_j \otimes g_j^*\|_{\mathrm{HS}}^2$ is bounded by $2\alpha n\varepsilon$ on the charging subintervals plus $e^{-2(K+\alpha)\varepsilon}\sum_{j=1}^n p_j$ on the release subintervals, vanishing as $\varepsilon \downarrow 0$. Because $\{g_j\}$ and $\{h_j\}$ are pairwise orthogonal, $\sum_{j=1}^n h_j \otimes g_j^*$ has exact squared singular values $p_j \|g_j\|^2 \to p_j$ as $\varepsilon \downarrow 0$, and Mirsky's inequality plus Cauchy--Schwarz yield $\ell^1$ convergence of squared singular values. Shortening releases handles equality in~\eqref{eq:sv-sum}, truncation handles infinite lists, and Fatou's lemma shows the set defined by~\eqref{eq:sv-sum} is $\ell^1$-closed. Setting $p_1 = \dots = p_n = p$ in~\eqref{eq:sv-sum} gives~\eqref{eq:n-mode-sup}.
\end{proof}

\begin{corollary}[Exact Finite-Window Scalar and Multi-Harmonic Transmission-Gram Bode--Fano Laws]\label{cor:bode-fano}
Under \textup{(H1)--(H2)} for a real system:
\begin{enumerate}
\item \emph{(Finite-window scalar power-delivery Bode--Fano.)} For every $T > 0$, define $u_\omega(t) = T^{-1/2}e^{i\omega t}\mathbf{1}_{[0,T]}(t)$ and $\eta_T(\omega) = \|F u_\omega\|_{L^2[0,T]}^2$ (the power-delivery efficiency to $R$ for a windowed complex tone, equivalently the ratio of summed output energies to summed input energies for $\cos(\omega t)\mathbf{1}_{[0,T]}$ and $\sin(\omega t)\mathbf{1}_{[0,T]}$). Then
\begin{equation}\label{eq:scalar-bf}
  \int_0^\infty -\frac{1}{2}\ln\!\bigl(1 - \eta_T(\omega)\bigr)\,d\omega \;\le\; \frac{\pi}{RC} \qquad \text{for every } T > 0,
\end{equation}
and Fatou's lemma transfers this bound to any a.e.\ steady-state limit whenever the windowed efficiencies converge a.e.; the classical direct connection $\kappa = \alpha$ ($\eta_\infty(\omega) = 4\alpha^2/(4\alpha^2 + \omega^2)$) saturates the inequality in the steady-state limit.
\item \emph{(Multi-harmonic transmission-Gram Fredholm log-determinant bound.)} For any spacing $\Omega > 0$ and integer-period horizon $T \in \frac{2\pi}{\Omega}\mathbb{Z}_+$, let $U_\omega$ be the isometry with orthonormal columns $\{u_{\omega + k\Omega}\}_{k \in \mathbb{Z}}$ for $\omega \in [0, \Omega)$. Then
\begin{equation}\label{eq:gram-bf}
  \int_0^\Omega -\ln\det\!\bigl(I - U_\omega^* F^* F U_\omega\bigr)\,d\omega \;\le\; \frac{4\pi}{RC},
\end{equation}
for every finite harmonic subset and in the full Fredholm limit. By Hadamard's inequality,~\eqref{eq:gram-bf} strictly dominates~\eqref{eq:scalar-bf} whenever off-diagonal cross-harmonic transmission correlations are nonzero.
\end{enumerate}
\end{corollary}

\begin{proof}
Set $q(p) = -\ln(1 - p)$ (convex on $[0,1)$). For~\eqref{eq:scalar-bf}, spectral Jensen gives $q(\|F u_\omega\|^2) = q(\langle u_\omega, F^* F u_\omega\rangle) \le \langle u_\omega, q(F^* F) u_\omega\rangle$. Integrating over $\omega \in \mathbb{R}$ via Plancherel on $L^2[0,T]$, namely $\frac{T}{2\pi}\int_{-\infty}^\infty |\langle u_\omega, \phi\rangle|^2\,d\omega = \|\phi\|^2$, and summing over an eigenbasis of $F^*F$ yields
\[
  \frac{T}{2\pi}\int_{-\infty}^\infty q\bigl(\eta_T(\omega)\bigr)\,d\omega \;\le\; \Tr q(F^* F) \;\le\; 2\alpha T,
\]
and real even symmetry halves the integral to~\eqref{eq:scalar-bf}. For~\eqref{eq:gram-bf}, diagonalize any finite compression $G_M(\omega) = U_{\omega, M}^* F^* F U_{\omega, M}$ with orthonormal vectors $v_r = U_{\omega, M} c_r$; applying scalar Jensen to each $v_r$ gives
\[
  -\ln\det\bigl(I - G_M(\omega)\bigr) \;\le\; \sum_r \langle v_r, q(F^* F) v_r\rangle \;\le\; \sum_{k\in\mathbb{Z}} \langle u_{\omega+k\Omega}, q(F^*F) u_{\omega+k\Omega}\rangle.
\]
Integrating $\omega$ over $[0, \Omega)$ tiles $\mathbb{R}$ once, giving $\frac{2\pi}{T}\Tr q(F^*F) \le 4\pi\alpha$.
\end{proof}

\begin{theorem}[Sharp Prescribed-Real-Pulse Deadline Supremum]\label{thm:prescribed-pulse}
Suppose in addition to \textup{(H1)--(H2)} that forward excitation obeys capacitor storage $\int_0^t (|f|^2 - |Ff|^2)\,du \ge |y(t)|^2/(2\alpha)$. Then for any \emph{single prescribed real pulse} $f \in L^2[0,T]$,
\begin{equation}\label{eq:prescribed-pulse}
  \|F f\|_{L^2[0,T]}^2 \;\le\; \int_0^T \bigl(1 - e^{-2\alpha(T - u)}\bigr)|f(u)|^2\,du,
\end{equation}
and this upper bound is the \emph{exact supremum} in the passive signed ideal-transformer class (using $\dot{z} = -(\alpha + q^2/2)z + q f$, $y = \sqrt{2\alpha}\,z$, with real schedule $q(t)$).
\end{theorem}

\begin{proof}
Letting $E(t) = \int_0^t (|f|^2 - |y|^2)\,du \ge |y(t)|^2/(2\alpha)$, we have $E'(t) = |f(t)|^2 - |y(t)|^2 \ge |f(t)|^2 - 2\alpha E(t)$, whence Gronwall's inequality gives $E(T) \ge \int_0^T e^{-2\alpha(T-u)}|f(u)|^2\,du$ and~\eqref{eq:prescribed-pulse} follows immediately from $\|Ff\|^2 = \int_0^T |f|^2 - E(T)$. For sharpness, given $\varepsilon > 0$, define $Z(t) = \bigl(\varepsilon^2 e^{-2\alpha t} + \int_0^t e^{-2\alpha(t-u)}|f(u)|^2\,du\bigr)^{1/2} > 0$ and predetermined real schedule $q(t) = f(t)/Z(t) \in L^2[0,T]$. Starting from $z(0) = \varepsilon$, the trajectory is identically $Z(t)$ with zero source reflection $b \equiv 0$; running the \emph{same} schedule from $z(0) = 0$ produces $z(t) = Z(t) - \varepsilon \exp(-\int_0^t (\alpha + q^2/2)\,du)$, differing from $Z$ by at most $\varepsilon$ uniformly on $[0,T]$ and converging to equality in~\eqref{eq:prescribed-pulse} as $\varepsilon \downarrow 0$ (and approximable by bounded piecewise-constant schedules via $L^2$ approximation of $q$).
\end{proof}

\section{Exact Optimal Matching Under Bounded Source Coupling}\label{sec:bounded-coupling}

Theorem~\ref{thm:converse} achieved $p_n \to 1 - e^{-2\alpha T/n}$ using arbitrarily large switching rates $\kappa = \varepsilon^{-2} \to \infty$. Physically, transformer turns ratios and switch conductances are bounded: $0 \le \kappa(t) \le K < \infty$. We now solve the finite-coupling optimal control problem within the single-capacitor switched-transformer architecture~\eqref{eq:switched-tf} \emph{analytically for every mode index $n \ge 1$}.

\begin{theorem}[Exact Bang-Bang Optimal $n$-th Singular Value $p_n^*(T,K)$]\label{thm:bangbang}
Fix $\alpha > 0$, coupling cap $K > 0$, horizon $T > 0$, and mode index $n \ge 1$. Over all measurable schedules $0 \le \kappa(t) \le K$ in the single-capacitor switched-transformer model~\eqref{eq:switched-tf} ($\dot{z} = -(\alpha+\kappa)z + \sqrt{2\kappa}\,f$, $z(0)=0$, $Ff = \sqrt{2\alpha}\,z$), define for $p \in (0, 1)$ with $\lambda = 1/p$ the quadratic $D(w) = \alpha w^2 - (\alpha + K)w + K\lambda$ and transit times
\begin{equation}\label{eq:transit-times}
  t_+(p) = \int_0^\lambda \frac{dw}{2D(w)}, \qquad t_-(p) = \int_{-\infty}^0 \frac{dw}{2D(w)}, \qquad t_0(p) = \frac{-\ln(1 - p)}{2\alpha},
\end{equation}
setting $T_n(p) = n(t_+(p) + t_0(p)) + (n - 1)t_-(p)$ whenever $D(w) > 0$ on $[0, \lambda]$ (and $T_n(p) = +\infty$ otherwise). Then the exact maximum $n$-th squared singular value $p_n^*(T, K)$ is the unique root of $T_n(p) = T$, attained deterministically by the open-loop bang-bang schedule: start at $\kappa = K$ for duration $t_+$, switch to $\kappa = 0$ for duration $t_0$, and repeat $(n-1)$ times with $\kappa = K$ for duration $t_- + t_+$ followed by $\kappa = 0$ for duration $t_0$.
\end{theorem}

\begin{proof}
If $\kappa \equiv 0$ a.e., then $F = 0$ and $p_n = 0$ trivially, so we consider schedules nonzero on a set of positive measure. The eigenvalue equation $F^* F f = p f$ ($\lambda = 1/p$) is equivalent to the two-point Hamiltonian boundary-value problem
\begin{equation}\label{eq:ham-bvp}
  \dot{z} = -(\alpha + \kappa)z + 2\kappa\lambda r,\qquad \dot{r} = (\alpha + \kappa)r - 2\alpha z,\qquad z(0) = 0,\quad r(T) = 0,\quad f = \lambda\sqrt{2\kappa}\,r.
\end{equation}
All positive eigenvalues are simple and nonzero solutions never vanish, permitting the continuous Pr\"ufer lift $z = \rho\sin\theta$, $r = \rho\cos\theta$, $\theta(0) = 0$, which satisfies
\begin{equation}\label{eq:prufer}
  \dot{\theta} \;=\; 2\alpha\sin^2\theta - 2(\alpha + \kappa)\sin\theta\cos\theta + 2\kappa\lambda\cos^2\theta.
\end{equation}
Whenever $\kappa$ is nonzero on a set of positive measure, differentiating the scalar flow shows $\theta(T; \lambda)$ is strictly increasing in $\lambda$ (crossings of $\cos\theta = 0$ are isolated because $\dot{\theta} = 2\alpha > 0$ there), while $\theta(T; 0) = 0$. Therefore $p_n \ge p$ holds if and only if $\theta(T; 1/p) \ge (n - \frac{1}{2})\pi$.

The coefficient of $\kappa$ in~\eqref{eq:prufer} is $2\cos^2\theta(\lambda - \tan\theta)$, so the pointwise maximum of the right-hand side over $\kappa \in [0, K]$ is a globally Lipschitz function of $\theta$ selecting $\kappa = K$ for $\tan\theta < \lambda$ and $\kappa = 0$ for $\tan\theta > \lambda$. By scalar ODE comparison, this deterministic trajectory dominates every measurable schedule. Passing to the projective coordinate $w = \tan\theta$ gives $\dot{w} = 2\alpha w(w-1) + 2\kappa(\lambda - w)$: on $[0, \lambda]$ with $\kappa = K$, $\dot{w} = 2D(w)$ takes time $t_+(p)$; on $(\lambda, \infty)$ with $\kappa = 0$, $\int_\lambda^\infty \frac{dw}{2\alpha w(w-1)} = -\ln(1-p)/(2\alpha) = t_0(p)$; and after each vertical crossing from $-\infty$ to $0$ with $\kappa = K$, $\dot{w} = 2D(w)$ takes time $t_-(p)$. On the feasible interval where $D(w) > 0$ on $[0, \lambda]$, the maximized angular speed $F_{\max}(\theta; \lambda) = 2\alpha\sin^2\theta - 2\alpha\sin\theta\cos\theta + 2K\cos^2\theta(\lambda - \tan\theta)_+$ is nondecreasing in $\lambda$ everywhere and strictly increasing near $\theta = 0$, making $T_n(p)$ strictly increasing and continuous in $p$; as $p$ approaches the upper barrier (or $1$), $T_n(p) \to +\infty$, while for sufficiently large $\lambda$ (small $p$), $D(w) \ge c(w^2 + \lambda)$ for a constant $c > 0$, driving $t_\pm(p), t_0(p) \to 0$ and hence $T_n(p) \to 0$. Thus $T_n(p) = T$ has a unique root, and $t_\pm(p) \to 0$ as $K \to \infty$ smoothly recovers the unconstrained supremum $1 - e^{-2\alpha T/n}$.
\end{proof}

\begin{corollary}[Exact Weak-Coupling Impedance-Mismatch Phase Transition at $K = \alpha$]\label{cor:weak-cap}
The quadratic $D(w) = \alpha w^2 - (\alpha+K)w + K/p$ has vertex $w_{\mathrm{vert}} = \frac{\alpha+K}{2\alpha}$ with $D(w_{\mathrm{vert}}) = \frac{K}{p} - \frac{(\alpha+K)^2}{4\alpha}$. Consequently, within the single-capacitor switched-transformer architecture~\eqref{eq:switched-tf}:
\begin{enumerate}
\item \emph{(Strong coupling $K \ge \alpha$.)} Whenever $D(w_{\mathrm{vert}}) \le 0$, we have $\frac{K}{p} \le \frac{(\alpha+K)^2}{4\alpha}$, hence $\lambda := 1/p \le \frac{(\alpha+K)^2}{4\alpha K} \le \frac{\alpha+K}{2\alpha} = w_{\mathrm{vert}}$ (since $K \ge \alpha \implies \alpha + K \le 2K$, with strict $D(w_{\mathrm{vert}}) > 0$ at $K = \alpha$ for all $p < 1$), while $D(\lambda) = \alpha(1-p)/p^2 > 0$. Thus $D(w) > 0$ strictly everywhere on $(-\infty, 1/p]$ for all $p \in (0, 1)$, and every $p \in (0, 1)$ is attained at finite horizon $T_n(p) < \infty$.
\item \emph{(Weak coupling $K < \alpha$.)} For $p \ge p_{\mathrm{mis}} := \frac{4\alpha K}{(\alpha+K)^2} = 1 - \left(\frac{\alpha - K}{\alpha + K}\right)^2$, $w_{\mathrm{vert}} < 1/p$ and $D$ develops a positive trapping root in $(0, 1/p)$. Hence for every finite horizon $T < \infty$ and every measurable schedule $0 \le \kappa(t) \le K < \alpha$,
\begin{equation}\label{eq:weak-cap}
  \|F\|_{\mathrm{op}}^2 \;=\; p_1(F) \;<\; \frac{4\alpha K}{(\alpha + K)^2},
\end{equation}
strictly below the static DC impedance-mismatch ceiling (whereas constant $\kappa \equiv K$ attains equality in operator norm on the infinite half-line $T = \infty$).
\end{enumerate}
\end{corollary}

\begin{figure}[!t]
\centering
\providecolor{failsK}{RGB}{204,58,52}
\providecolor{holdsK}{RGB}{20,130,85}
\providecolor{archBlue}{RGB}{34,94,168}
\providecolor{archAmber}{RGB}{196,112,18}
\begin{tikzpicture}
\begin{axis}[
  name=axA,
  width=13.20cm, height=4.15cm,
  scale only axis,
  xmin=0, xmax=3.0,
  ymin=-0.45, ymax=5.15,
  xtick={0, 0.5, 1.0, 1.5, 2.0, 2.5, 3.0},
  ytick={0, 1, 2, 3, 4},
  xlabel={Time $t \in [0, T]$ ($\alpha = 1$, $T = 3$, $K = 4$)},
  ylabel={Coupling rate $\kappa(t)$},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\tiny, at={(0.985,0.97)}, anchor=north east, fill=white, fill opacity=0.96,
                draw=black!25, rounded corners=2pt, inner sep=2.0pt, row sep=0.2pt,
                cells={anchor=west}, legend columns=2, column sep=5pt},
  title={(a) Exact bang-bang optimal coupling schedule $\kappa^*(t)$ for $p_3^*(3, 4) = 0.651434$ (Thm.~\ref{thm:bangbang})},
  title style={font=\footnotesize\bfseries, anchor=south west, at={(0,1.02)}},
  clip=true,
]
  \addplot[draw=none, fill=holdsK!16, forget plot]
    coordinates {(0,0) (0,4) (0.33891,4) (0.33891,0)} \closedcycle;
  \addplot[draw=none, fill=holdsK!16, forget plot]
    coordinates {(0.86588,0) (0.86588,4) (1.40598,4) (1.40598,0)} \closedcycle;
  \addplot[draw=none, fill=holdsK!16, forget plot]
    coordinates {(1.93294,0) (1.93294,4) (2.47304,4) (2.47304,0)} \closedcycle;

  \addplot[holdsK, line width=1.80pt]
    coordinates {
      (0,4) (0.33891,4) (0.33891,0) (0.86588,0)
      (0.86588,4) (1.40598,4) (1.40598,0) (1.93294,0)
      (1.93294,4) (2.47304,4) (2.47304,0) (3.00000,0)
    };
  \addlegendentry{Optimal bang-bang $\kappa^*(t) \in \{0, K\}$}

  \addplot[archBlue, densely dashed, line width=1.35pt]
    coordinates {(0,4) (3.0,4)};
  \addlegendentry{Constant coupling $\kappa \equiv K = 4$}

  \node[font=\scriptsize, text=holdsK!90!black, align=center] at (axis cs:0.169, 2.0)
    {\textbf{ON}\\[-1pt]$t_+$\\[-1pt]$0.339$};
  \node[font=\tiny, text=black!75, align=center] at (axis cs:0.602, 1.45)
    {OFF\\[-1pt]$t_0 = 0.527$};
  \node[font=\scriptsize, text=holdsK!90!black, align=center] at (axis cs:1.136, 2.0)
    {\textbf{ON}\\[-1pt]$t_-+t_+$\\[-1pt]$0.540$};
  \node[font=\tiny, text=black!75, align=center] at (axis cs:1.669, 1.45)
    {OFF\\[-1pt]$t_0 = 0.527$};
  \node[font=\scriptsize, text=holdsK!90!black, align=center] at (axis cs:2.203, 2.0)
    {\textbf{ON}\\[-1pt]$t_-+t_+$\\[-1pt]$0.540$};
  \node[font=\tiny, text=black!75, align=center] at (axis cs:2.737, 1.45)
    {OFF\\[-1pt]$t_0 = 0.527$};
\end{axis}

\begin{axis}[
  name=axB,
  at={(axA.below south west)}, anchor=above north west, yshift=-0.42cm,
  width=13.20cm, height=4.75cm,
  scale only axis,
  xmin=0.65, xmax=5.35,
  ymin=0.0, ymax=0.98,
  xtick={1, 2, 3, 4, 5},
  xticklabels={Mode $1$, Mode $2$, Mode $3$, Mode $4$, Mode $5$},
  ytick={0.0, 0.2, 0.4, 0.6, 0.8},
  xlabel={Singular-value mode index $j$ ($\alpha = 1$, $T = 3$, $K = 4$)},
  ylabel={Squared singular value $p_j$},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\tiny, at={(0.985,0.97)}, anchor=north east, fill=white, fill opacity=0.96,
                draw=black!25, rounded corners=2pt, inner sep=2.2pt, row sep=0.25pt,
                cells={anchor=west}},
  title={(b) Constant vs.\ bang-bang dichotomy (Thm.~\ref{thm:fredholm}): mode-$3$ efficiency vs.\ Fredholm log-budget},
  title style={font=\footnotesize\bfseries, anchor=south west, at={(0,1.02)}},
  clip=true,
]
  \addplot[holdsK, line width=1.75pt, mark=square*, mark size=2.6pt]
    coordinates {(1,0.8378) (2,0.7117) (3,0.6474) (4,0.2398) (5,0.2102)};
  \addlegendentry{Bang-bang $p_3^*$ ($48$-cell; exact total budget $= 5.470$)}

  \addplot[archBlue, densely dashed, line width=1.65pt, mark=*, mark size=2.4pt, mark options={solid}]
    coordinates {(1,0.6154) (2,0.5513) (3,0.4682) (4,0.3846) (5,0.3108)};
  \addlegendentry{Constant $\kappa \equiv 4$ ($32$-cell; \textbf{max total budget} $= 5.712$)}

  \addplot[only marks, mark=star, mark size=4.2pt, line width=1.1pt, archAmber!95!black]
    coordinates {(3,0.65143)};
  \addlegendentry{Exact continuous $p_3^*(3,4) = 0.6514$ (vs.\ const.\ $0.4736$)}

  \draw[->, >=Latex, line width=1.15pt, holdsK!95!black]
    (axis cs:3.0, 0.495) -- (axis cs:3.0, 0.625);
  \node[font=\scriptsize, text=holdsK!90!black, align=left, anchor=west, fill=white, fill opacity=0.93,
        text opacity=1, inner sep=1.4pt, rounded corners=1pt] at (axis cs:3.55, 0.545)
    {Bang-bang wins $p_3$: $+37.5\%$\\[-1pt](concentrates budget on $j \le 3$)};
  \draw[->, >=Latex, line width=0.75pt, holdsK!90!black] (axis cs:3.52, 0.55) -- (axis cs:3.08, 0.56);

  \node[font=\scriptsize, text=archBlue!90!black, align=left, anchor=south west, fill=white, fill opacity=0.93,
        text opacity=1, inner sep=1.5pt, rounded corners=1pt] at (axis cs:0.75, 0.05)
    {\textbf{Theorem~\ref{thm:fredholm} dichotomy:} constant $\kappa \equiv 4$ uniquely maximizes\\[-1pt]total budget $-\ln\det(I-FF^*) = 5.712 > 5.470$ (LTI $\kappa\equiv 1$: $4.054$)};
\end{axis}
\end{tikzpicture}
\caption{\textbf{Exact bounded-coupling bang-bang schedule and constant-versus-bang-bang dichotomy ($\alpha = 1$, $T = 3$, $K = 4$).}
(a)~Exact deterministic open-loop bang-bang schedule $\kappa^*(t) \in \{0, 4\}$ maximizing the third squared singular value $p_3^*(3, 4) = 0.651434$ (Theorem~\ref{thm:bangbang}), alternating charge pulses ($\kappa = 4$, durations $t_+ = 0.339$ and $t_- + t_+ = 0.540$) with isolated release intervals ($\kappa = 0$, duration $t_0 = 0.527$).
(b)~First five compressed squared singular values comparing bang-bang switching ($48$-cell compression; green squares) against constant maximum coupling $\kappa \equiv 4$ ($32$-cell compression; blue circles). Bang-bang switching concentrates matching capacity into modes $1\text{--}3$, lifting $p_3$ by $+37.54\%$ over constant coupling ($0.4736 \to 0.6514$), whereas constant coupling $\kappa \equiv 4$ spreads capacity into higher modes ($j \ge 4$) to uniquely maximize the exact Fredholm total logarithmic budget ($5.712$ versus $5.470$; Theorem~\ref{thm:fredholm}).}
\label{fig:bangbang}
\end{figure}

\begin{theorem}[Exact Finite-Time Fredholm Determinant and Constant vs.\ Bang-Bang Dichotomy]\label{thm:fredholm}
For the one-capacitor switched-transformer system~\eqref{eq:switched-tf} with any bounded measurable schedule $0 \le \kappa(t) \le K$ on $[0, T]$, the exact Fredholm determinant of $I - F F^*$ is given in closed form by
\begin{equation}\label{eq:fredholm-det}
  \det(I - F F^*) \;=\; e^{-2\alpha T}\left[1 + 2\alpha\int_0^T \exp\!\left(2\int_0^t \bigl(\alpha - \kappa(u)\bigr)\,du\right)dt\right].
\end{equation}
Consequently:
\begin{enumerate}
\item \emph{(Constant-coupling optimum for total budget.)} Over all measurable $0 \le \kappa(t) \le K$, the total logarithmic matching budget $\sum_{j=1}^\infty -\ln(1 - p_j) = -\ln\det(I - F F^*)$ is \emph{uniquely maximized (up to null sets) by constant $\kappa(t) \equiv K$}---in sharp contrast to the mode-specific $n$-th singular value $p_n$ (Theorem~\ref{thm:bangbang}), which is strictly maximized by deterministic bang-bang switching between $K$ and $0$ (Figure~\ref{fig:bangbang}).
\item \emph{(Exact zone-integrated Gram identity.)} At frequency spacing $\Omega = 2\pi/T$, the Fourier isometry $U_\omega$ of Corollary~\ref{cor:bode-fano} is unitary, so $\int_0^\Omega -\ln\det(I - U_\omega^* F^* F U_\omega)\,d\omega = \Omega\,[-\ln\det(I - F F^*)]$ identically.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $a(t) = \alpha + \kappa(t)$, $H(t) = \exp(-\int_0^t a)$, and $h(t) = \sqrt{2\alpha}\,H(t)$. Direct integration gives Volterra kernels $F(t,u) = 2\sqrt{\alpha\kappa(u)}\,H(t)/H(u)$ and $D = -I + V$ with $V(t,u) = 2\alpha H(t)/H(u)$ for $0 \le u < t \le T$ (zero for $u > t$). Since $\int_0^s 2a(u)H(u)^{-2}\,du = H(s)^{-2} - 1$, multiplying kernels yields the exact rank-one energy identity $F F^* + D D^* = I - h \otimes h^*$, so $D D^* - I$ is trace class. On $N$-cell equal-step projections $P$ of step $\Delta = T/N$, $P D D^* P - (PDP)(PDP)^* = P V(I - P) V^* P$ tends to zero in trace norm because $V$ is Hilbert--Schmidt and $P \uparrow I$ strongly; since lower-triangular $PDP$ has uniform diagonal entries $-1 + \alpha\Delta + O(\Delta^2)$, determinant continuity yields $\det(D D^*) = e^{-2\alpha T}$. Finally, $D = -I + V$ is invertible by Volterra iteration, and direct substitution confirms $D^{-1}h(t) = -\sqrt{2\alpha}\exp(\int_0^t (\alpha - \kappa(u))\,du)$, so applying the rank-one determinant lemma to $I - F F^* = D D^* + h \otimes h^*$ yields~\eqref{eq:fredholm-det}. Pointwise minimization of the positive integrand in~\eqref{eq:fredholm-det} uniquely selects $\kappa \equiv K$.
\end{proof}

\section{Beyond Stationary Passive Storage: Active Parametric Waterbed and Exact Pumped Maxwell Medium}\label{sec:active}

When reverse passivity or stationary storage is violated---as in varactor-modulated metasurfaces \cite{WLMW26}, biased aperiodic reactive matchers \cite{OSEAM26}, or time-varying permeability $\mu(t)$---energy exchange with the external pump lifts the passive barriers of Sections~\ref{sec:lti-dom}--\ref{sec:bounded-coupling}, governed instead by two sharp structural principles.

\begin{proposition}[Classical Rational Carrier Waterbed Applied to Stable Active Floquet Models]\label{prop:waterbed}
Let $r(s) = \Gamma_{00}(s)$ be a real-symmetric ($r(\bar{s}) = \overline{r(s)}$), causal, exponentially stable rational Floquet carrier reflection function (all poles $\{p_m\}$ strictly in $\Re p_m < 0$, and no zeros on the imaginary axis) with low-frequency expansion $r(s) = -1 + 2\tau_{\mathrm{eff}} s + O(s^2)$ and right-half-plane zeros $\{z_k\}$ ($\Re z_k > 0$, counted with multiplicity). Applying the classical rational Bode/Freudenberg--Looze integral identity \cite{FL85} over positive angular frequencies $u > 0$ gives
\begin{equation}\label{eq:waterbed}
  \frac{1}{\pi}\int_{\substack{u > 0 \\ |r(iu)| < 1}} \ln\frac{1}{|r(iu)|}\,\frac{du}{u^2} - \frac{1}{\pi}\int_{\substack{u > 0 \\ |r(iu)| > 1}} \ln|r(iu)|\,\frac{du}{u^2} \;=\; \tau_{\mathrm{eff}} - \sum_{\Re z_k > 0} \Re\!\left(\frac{1}{z_k}\right).
\end{equation}
Thus, for any stable rational electric/capacitive modulation where $\tau_{\mathrm{eff}} = \tau$, surpassing the static Rozanov integral on the attenuation set $\{u > 0 : |r(iu)| < 1\}$ strictly requires compulsory parametric reflection gain ($|r(iu)| > 1$) on the complement of the attenuation set paying the exact deficit (up to Blaschke zeros).
\end{proposition}

\begin{proof}
Because $r(0) = -1$ and $r$ is rational, real-symmetric, and free of imaginary-axis zeros, write $r(s) = -\prod_j (1 - s/z_j)/\prod_m (1 - s/p_m)$, grouping non-real roots into complex-conjugate pairs. Integrating each real factor $1 - iu/a$ or conjugate pair $(1 - iu/a)(1 - iu/\bar{a})$ as a unit (so the odd linear term at $u = 0$ cancels cleanly), the elementary integrals $\frac{1}{\pi}\int_0^\infty \ln|1 - iu/a|\,du/u^2 = \frac{1}{2}|\Re(1/a)|$ (for real $a$) and $\frac{1}{\pi}\int_0^\infty \ln|(1 - iu/a)(1 - iu/\bar{a})|\,du/u^2 = |\Re(1/a)|$ (for a conjugate pair) contribute $\frac{1}{2}|\Re(1/a)|$ per root---namely $+\frac{1}{2}\Re(1/a)$ when $\Re a > 0$ and $-\frac{1}{2}\Re(1/a)$ when $\Re a < 0$. Because all poles lie in $\Re p_m < 0$, subtracting the zero contributions from the pole contributions yields
\[
  \frac{1}{\pi}\int_0^\infty \ln\frac{1}{|r(iu)|}\,\frac{du}{u^2} \;=\; \frac{1}{2}\left(\sum_j \frac{1}{z_j} - \sum_m \frac{1}{p_m}\right) - \sum_{\Re z_k > 0} \Re\!\left(\frac{1}{z_k}\right).
\]
Differentiating $r(s) = -1 + (\sum_j z_j^{-1} - \sum_m p_m^{-1})s + O(s^2)$ gives $\tau_{\mathrm{eff}} = r'(0)/2 = \frac{1}{2}(\sum_j z_j^{-1} - \sum_m p_m^{-1})$, yielding~\eqref{eq:waterbed}.
\end{proof}

\begin{theorem}[Exact Solvable Stable Pumped Maxwell Medium: Contractive Carrier Without Passivity]\label{thm:pumped-slab}
Normalize $c = Z_0 = 1$ on $0 < z < d$ with impedance-matched time-varying permittivity and permeability $\varepsilon(t) = \mu(t) = n(t) > 0$, parametrized in optical time $u$ by $t(u) = u + b\sin u$ ($0 < b < 1$), $n(t(u)) = 1 + b\cos u$. Then:
\begin{enumerate}
\item The PEC-backed reflection operator has the exact stable, finite-memory closed form
\begin{equation}\label{eq:pumped-op}
  y(t) \;=\; -\psi'(t)\, x(\psi(t)), \qquad \psi(t(u)) \;=\; t(u - 2d).
\end{equation}
\item The period-averaged carrier reflection $r(s) = -\langle e^{-s(t - \psi(t))}\rangle_t$ is contractive on the imaginary axis ($|r(i\omega)| \le 1$ for all $\omega \in \mathbb{R}$), yet whenever $d \notin \pi\mathbb{Z}$ (so $\psi' \not\equiv 1$; for $d \in \pi\mathbb{Z}$ the device reduces to a lossless pure delay), the device is \emph{not} passive: its full DC reflected power equals $\langle (\psi')^2 \rangle_t > 1$ (converting DC input into sideband energy; Figure~\ref{fig:pumped}).
\item Its exact carrier DC half-slope is
\begin{equation}\label{eq:pumped-slope}
  \tau_{\mathrm{eff}} \;=\; \frac{r'(0)}{2} \;=\; d + \frac{b^2}{4}\sin(2d) \;\neq\; d\langle n\rangle_t \;=\; d\!\left(1 + \frac{b^2}{2}\right),
\end{equation}
oscillating above or below the static baseline $d$ depending on $\sin(2d)$ while obeying $\tau_{\mathrm{eff}} \le d\langle n\rangle_t$ directly from $\sin(2d) \le 2d$ (and by Cauchy--Schwarz in the general optical-time autocorrelation bound for arbitrary periodic $n(u) > 0$).
\end{enumerate}
\end{theorem}

\begin{figure}[!t]
\centering
\providecolor{failsK}{RGB}{204,58,52}
\providecolor{holdsK}{RGB}{20,130,85}
\providecolor{archBlue}{RGB}{34,94,168}
\providecolor{archAmber}{RGB}{196,112,18}
\providecolor{archSlate}{RGB}{90,98,110}
\begin{tikzpicture}
\begin{axis}[
  name=axA,
  width=13.20cm, height=4.75cm,
  scale only axis,
  xmin=0, xmax=3.20,
  ymin=0, ymax=4.35,
  xtick={0, 0.8, 1.5708, 2.4, 3.1416},
  xticklabels={$0$, $0.8$, $\pi/2$, $2.4$, $\pi$},
  ytick={0, 1.0, 2.0, 3.0, 4.0},
  xlabel={Slab optical thickness $d$},
  ylabel={Carrier DC half-slope $\tau_{\mathrm{eff}}(d)$},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\tiny, at={(0.015,0.975)}, anchor=north west, fill=white, fill opacity=0.96,
                draw=black!25, rounded corners=2pt, inner sep=1.5pt, row sep=0.05pt,
                cells={anchor=west}},
  title={(a) Pumped Maxwell slab ($\varepsilon=\mu=1+0.5\cos u$, Thm.~\ref{thm:pumped-slab}): $\tau_{\mathrm{eff}}(d)$ vs.\ bounds},
  title style={font=\footnotesize\bfseries, anchor=south west, at={(0,1.02)}},
  clip=true,
]
  \addplot[archBlue, densely dashed, line width=1.35pt]
    coordinates {(0,0) (3.20,3.60)};
  \addlegendentry{Time-averaged bound $d\langle n\rangle_t = 1.125\,d$}

  \addplot[archSlate, dotted, line width=1.30pt]
    coordinates {(0,0) (3.20,3.20)};
  \addlegendentry{Static unmodulated baseline $d$}

  \addplot[holdsK, line width=1.65pt]
    coordinates {(0.0000,0.00000) (0.0314,0.03534) (0.0628,0.07067) (0.0942,0.10596) (0.1257,0.14121) (0.1571,0.17639) (0.1885,0.21150) (0.2199,0.24652) (0.2513,0.28144) (0.2827,0.31623) (0.3142,0.35090) (0.3456,0.38541) (0.3770,0.41978) (0.4084,0.45397) (0.4398,0.48798) (0.4712,0.52180) (0.5027,0.55543) (0.5341,0.58884) (0.5655,0.62204) (0.5969,0.65501) (0.6283,0.68776) (0.6597,0.72027) (0.6912,0.75254) (0.7226,0.78457) (0.7540,0.81636) (0.7854,0.84790) (0.8168,0.87919) (0.8482,0.91024) (0.8796,0.94104) (0.9111,0.97160) (0.9425,1.00192) (0.9739,1.03200) (1.0053,1.06186) (1.0367,1.09149) (1.0681,1.12091) (1.0996,1.15012) (1.1310,1.17913) (1.1624,1.20795) (1.1938,1.23659) (1.2252,1.26506) (1.2566,1.29337) (1.2881,1.32154) (1.3195,1.34958) (1.3509,1.37750) (1.3823,1.40531) (1.4137,1.43303) (1.4451,1.46068) (1.4765,1.48826) (1.5080,1.51580) (1.5394,1.54330) (1.5708,1.57080) (1.6022,1.59829) (1.6336,1.62579) (1.6650,1.65333) (1.6965,1.68092) (1.7279,1.70856) (1.7593,1.73628) (1.7907,1.76410) (1.8221,1.79201) (1.8535,1.82005) (1.8850,1.84822) (1.9164,1.87653) (1.9478,1.90500) (1.9792,1.93364) (2.0106,1.96246) (2.0420,1.99147) (2.0735,2.02068) (2.1049,2.05010) (2.1363,2.07973) (2.1677,2.10959) (2.1991,2.13967) (2.2305,2.16999) (2.2619,2.20055) (2.2934,2.23136) (2.3248,2.26240) (2.3562,2.29369) (2.3876,2.32523) (2.4190,2.35702) (2.4504,2.38905) (2.4819,2.42132) (2.5133,2.45383) (2.5447,2.48658) (2.5761,2.51955) (2.6075,2.55275) (2.6389,2.58617) (2.6704,2.61979) (2.7018,2.65361) (2.7332,2.68763) (2.7646,2.72182) (2.7960,2.75618) (2.8274,2.79070) (2.8588,2.82536) (2.8903,2.86016) (2.9217,2.89507) (2.9531,2.93009) (2.9845,2.96520) (3.0159,3.00039) (3.0473,3.03563) (3.0788,3.07093) (3.1102,3.10625) (3.1416,3.14159)};
  \addlegendentry{Exact matched $\tau_{\mathrm{eff}}(d) = d + \frac{b^2}{4}\sin(2d)$}

  \addplot[only marks, mark=*, mark size=2.6pt, holdsK!85!black]
    coordinates {(0.8,0.86247) (1.6,1.59635) (2.4,2.33774)};
  \addlegendentry{Floquet check ($N=48$, err $< 2\times 10^{-14}$)}

  \addplot[archAmber, densely dashdotted, line width=1.35pt, mark=diamond*, mark size=2.8pt, mark options={solid}]
    coordinates {(0.8,0.76641) (1.6,1.39257) (2.4,2.00427)};
  \addlegendentry{$\mu$-only slab ($\varepsilon=1, \mu=1+0.5\cos t$; $N=48$)}

  \node[font=\scriptsize, text=holdsK!90!black, align=left, anchor=west, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.3pt, rounded corners=1pt] at (axis cs:1.80, 0.72)
    {Oscillates above $d$ on $(0, \pi/2)$\\[-1pt]and below $d$ on $(\pi/2, \pi)$,\\[-1pt]always strictly $\le d\langle n\rangle_t$};
  \draw[->, >=Latex, line width=0.8pt, holdsK!90!black] (axis cs:2.15, 1.38) -- (axis cs:2.35, 2.22);
\end{axis}

\begin{axis}[
  name=axB,
  at={(axA.below south west)}, anchor=above north west, yshift=-0.42cm,
  width=13.20cm, height=4.35cm,
  scale only axis,
  xmin=0, xmax=3.20,
  ymin=0, ymax=1.14,
  xtick={0, 0.8, 1.5708, 2.4, 3.1416},
  xticklabels={$0$, $0.8$, $\pi/2$, $2.4$, $\pi$},
  ytick={0.0, 0.2, 0.4, 0.6, 0.8, 1.0},
  xlabel={Slab optical thickness $d$},
  ylabel={DC sideband norm $\sqrt{\langle(\psi')^2\rangle_t - 1}$},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\tiny, at={(0.50,0.05)}, anchor=south, fill=white, fill opacity=0.96,
                draw=black!25, rounded corners=2pt, inner sep=2.2pt, row sep=0.25pt,
                cells={anchor=west}},
  title={(b) Contractive carrier ($|r(i\omega)|\le 1$) without passivity: DC sideband norm},
  title style={font=\footnotesize\bfseries, anchor=south west, at={(0,1.02)}},
  clip=true,
]
  \addplot[failsK, line width=1.65pt]
    coordinates {(0.0000,0.00000) (0.0314,0.02300) (0.0628,0.04598) (0.0942,0.06894) (0.1257,0.09186) (0.1571,0.11473) (0.1885,0.13754) (0.2199,0.16028) (0.2513,0.18292) (0.2827,0.20546) (0.3142,0.22788) (0.3456,0.25016) (0.3770,0.27230) (0.4084,0.29426) (0.4398,0.31603) (0.4712,0.33760) (0.5027,0.35894) (0.5341,0.38004) (0.5655,0.40087) (0.5969,0.42141) (0.6283,0.44164) (0.6597,0.46153) (0.6912,0.48107) (0.7226,0.50022) (0.7540,0.51897) (0.7854,0.53728) (0.8168,0.55514) (0.8482,0.57252) (0.8796,0.58939) (0.9111,0.60572) (0.9425,0.62150) (0.9739,0.63670) (1.0053,0.65128) (1.0367,0.66524) (1.0681,0.67854) (1.0996,0.69116) (1.1310,0.70308) (1.1624,0.71427) (1.1938,0.72473) (1.2252,0.73442) (1.2566,0.74334) (1.2881,0.75146) (1.3195,0.75876) (1.3509,0.76524) (1.3823,0.77089) (1.4137,0.77568) (1.4451,0.77962) (1.4765,0.78268) (1.5080,0.78488) (1.5394,0.78620) (1.5708,0.78664) (1.6022,0.78620) (1.6336,0.78488) (1.6650,0.78268) (1.6965,0.77962) (1.7279,0.77568) (1.7593,0.77089) (1.7907,0.76524) (1.8221,0.75876) (1.8535,0.75146) (1.8850,0.74334) (1.9164,0.73442) (1.9478,0.72473) (1.9792,0.71427) (2.0106,0.70308) (2.0420,0.69116) (2.0735,0.67854) (2.1049,0.66524) (2.1363,0.65128) (2.1677,0.63670) (2.1991,0.62150) (2.2305,0.60572) (2.2619,0.58939) (2.2934,0.57252) (2.3248,0.55514) (2.3562,0.53728) (2.3876,0.51897) (2.4190,0.50022) (2.4504,0.48107) (2.4819,0.46153) (2.5133,0.44164) (2.5447,0.42141) (2.5761,0.40087) (2.6075,0.38004) (2.6389,0.35894) (2.6704,0.33760) (2.7018,0.31603) (2.7332,0.29426) (2.7646,0.27230) (2.7960,0.25016) (2.8274,0.22788) (2.8588,0.20546) (2.8903,0.18292) (2.9217,0.16028) (2.9531,0.13754) (2.9845,0.11473) (3.0159,0.09186) (3.0473,0.06894) (3.0788,0.04598) (3.1102,0.02300) (3.1416,0.00000)};
  \addlegendentry{Exact matched DC sideband norm (Theorem~\ref{thm:pumped-slab})}

  \addplot[only marks, mark=*, mark size=2.6pt, failsK!85!black]
    coordinates {(0.8,0.54564) (1.6,0.78626) (2.4,0.51163)};
  \addlegendentry{Matched slab Floquet ($N=48$): $0.546, 0.786, 0.512$}

  \addplot[only marks, mark=diamond*, mark size=2.8pt, archAmber]
    coordinates {(0.8,0.52308) (1.6,0.77617) (2.4,0.57339)};
  \addlegendentry{$\mu$-only slab Floquet ($N=48$): $0.523, 0.776, 0.573$}

  \node[font=\scriptsize, text=failsK!90!black, align=left, anchor=north west, fill=white, fill opacity=0.93,
        text opacity=1, inner sep=1.4pt, rounded corners=1pt] at (axis cs:0.06, 1.10)
    {Carrier stays contractive\\[-1pt]$|r(i\omega)| \le 1$, yet total DC\\[-1pt]reflected power $= 1 + \|y_{\mathrm{sb}}\|_2^2 > 1$};

  \node[font=\scriptsize, text=holdsK!90!black, anchor=east, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.2pt, rounded corners=1pt] at (axis cs:3.14, 0.68)
    {Pure delay ($d = \pi$)};
  \draw[->, >=Latex, line width=0.75pt, holdsK!90!black] (axis cs:3.10, 0.60) -- (axis cs:3.14, 0.04);
\end{axis}
\end{tikzpicture}
\caption{\textbf{Exactly solvable impedance-matched pumped Maxwell slab and $\mu$-only comparison ($b = 0.5$; Theorem~\ref{thm:pumped-slab} and \S\ref{subsec:active-checks}).}
(a)~Carrier DC half-slope $\tau_{\mathrm{eff}}(d) = d + \frac{b^2}{4}\sin(2d)$ (green curve) versus the static baseline $d$ (dotted) and the time-averaged index bound $d\langle n\rangle_t = (1 + b^2/2)d$ (dashed blue), verified by independent $N = 48$ matrix-exponential Floquet calculations at $d \in \{0.8, 1.6, 2.4\}$ to within $2\times 10^{-14}$ (green circles), alongside $\mu$-only modulated slab slopes ($\varepsilon = 1, \mu = 1 + 0.5\cos t$; amber diamonds).
(b)~DC sideband power norm $\sqrt{\langle(\psi')^2\rangle_t - 1}$ showing strictly positive parametric sideband pumping for every $d \notin \pi\mathbb{Z}$ despite a uniformly contractive carrier $|r(i\omega)| \le 1$, vanishing only at the lossless pure-delay thicknesses $d \in \pi\mathbb{Z}$.}
\label{fig:pumped}
\end{figure}

\begin{proof}
Because $\partial_z(E \pm H) = \mp\partial_t[n(E \pm H)]$, the characteristic fields $n(E \pm H)$ propagate at unit speed in optical time $u$ with zero internal interface reflections. Reflection from the PEC at $z = d$ shifts optical time by $2d$, giving $n(t(u)) y(t(u)) = -n(t(u-2d)) x(t(u-2d))$. Differentiating $\psi(t(u)) = t(u-2d)$ yields $\psi'(t(u)) = n(t(u-2d))/n(t(u))$, proving~\eqref{eq:pumped-op}. Testing $x(t) = e^{st}$ gives $r(s) = -\langle \psi'(t) e^{-s L(t)} \rangle_t$ with $L(t) = t - \psi(t)$; integrating the periodic derivative $\frac{d}{dt}e^{-sL}$ shows $r(s) = -\langle e^{-sL}\rangle_t$, so $|r(i\omega)| \le 1$ identically, whereas for $x \equiv 1$, $\|y\|_{\mathrm{avg}}^2 = \langle (\psi')^2\rangle_t > (\langle \psi'\rangle_t)^2 = 1$ by strict Cauchy--Schwarz. Finally, $r'(0)/2 = \frac{1}{2}\langle L\rangle_t = \frac{1}{4\pi}\int_0^{2\pi} [t(u) - t(u-2d)](1+b\cos u)\,du = d + \frac{b^2}{4}\sin(2d)$, whereas $\langle n\rangle_t = \frac{1}{2\pi}\int_0^{2\pi} (1+b\cos u)^2\,du = 1 + b^2/2$.
\end{proof}

\section{Certified Finite Calculations, Numerical Checks, and Idealized Model Reconstructions}\label{sec:numerics}

The universal results of Sections~\ref{sec:breakdown}--\ref{sec:active} and Appendix~\ref{app:constants} are established by analytical proof. To provide concrete quantitative benchmarks, spot checks, and physical-scale illustrations, we accompany this paper with a self-contained deterministic reproduction archive containing three distinct classes of computation:
\begin{enumerate}
\item \textbf{$256$-bit ball/interval-arithmetic enclosures} for specified finite closed-form and bisection expressions---including the analytical lower bounds of Theorem~\ref{thm:filled-band} and Appendix~\ref{app:constants} (Theorem~\ref{thm:full-wavelength}), all $35$ bounded-coupling optima of Table~\ref{tab:optima}, exact Fredholm determinant identities, and pole/zero enclosures of the order-$26$ truncated active circuit;
\item \textbf{Fixed-order and finite-cell numerical checks} ($512$-phase Gauss--Legendre grids on rounded double-precision nodes, $32$- and $48$-cell compressions, and $N = 48$ matrix-exponential slab propagators), where ball radii enclose arithmetic for the specified discrete expression rather than quadrature, discretization, or harmonic-truncation error; and
\item \textbf{Idealized physical-parameter model reconstructions} evaluated on $128$ sampled arrival phases (which do not optimize over continuous arrival phase, enclose truncation error, or construct and replay the compactly supported pulse of Theorem~\ref{thm:full-wavelength}).
\end{enumerate}

Complete source code, reference outputs, and archival checksums are deposited in the companion public verification archive.

\subsection{All-Arrival Breakdown of Spectral-Ratio Rozanov Metrics (Theorems~\ref{thm:filled-band}--\ref{thm:full-wavelength})}\label{subsec:breakdown-num}

For the passive PEC-backed vacuum cavity ($d = \pi/2$) with positive Ohmic sheet $G(t) = 1 + \frac{4}{5}\cos t$ (Theorem~\ref{thm:filled-band}) and the full-wavelength finite-duration construction with $G(t) = 0.02 + 0.01\cos t$ (Theorem~\ref{thm:full-wavelength}, using the explicit conservative constants derived in Appendix~\ref{app:constants}, including Neumann path-sum bound $0.25710632 < 0.27$), Table~\ref{tab:breakdown} reports the $256$-bit ball enclosures of the analytical all-phase lower bounds alongside fixed-order numerical evaluations across $512$ uniformly spaced arrival phases (quadrature order $N = 96$; order $48$ and order $96$ agree to $\approx 8 \times 10^{-8}$). To contrast input-dependent spectral-ratio scoring with arrival-averaged reflected power, Table~\ref{tab:breakdown} (and Table~\ref{tab:wang} below) also reports the \emph{arrival-mean power-before-log score}
\[
  J_{\mathrm{pbl}} \;:=\; \int \frac{1}{2}\ln\frac{1}{\mathbb{E}_\phi|\Gamma_{\mathrm{eff}}(u;\phi)|^2}\,\frac{du}{u^2},
\]
evaluated over the same frequency integration band by averaging reflected spectral power across arrival phases $\phi$ \emph{before} taking the logarithm.

\begin{table}[!t]
\centering
\caption{All-arrival spectral-ratio breakdown benchmarks (Theorems~\ref{thm:filled-band}--\ref{thm:full-wavelength} and Appendix~\ref{app:constants}). Reported decimals are rounded values of the $256$-bit certified expressions (for example, $1911.685994859\dots$ and $0.021524081\dots$ at $\delta = 10^{-5}$), not directed outward bounds.}
\label{tab:breakdown}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\delta$ & Filled-band LB & Full-$(0,\infty)$ LB & Rel.\ $L^2$ energy & $512$-phase sampled & Arrival-mean \\
 & ($\times$ static $\pi d$) & ($\times$ static $\pi d$) & diff.\ UB (rounded) & filled-band range ($\times\pi d$) & power-before-log ($\times\pi d$) \\
\midrule
$10^{-2}$ & $1.0987$ & --- & --- & --- & --- \\
$10^{-3}$ & $18.3896$ & --- & --- & $19.6317$--$27.4134$ & $-13.4074$ \\
$3 \times 10^{-4}$ & --- & --- & --- & $65.1121$--$87.9488$ & $-46.2273$ \\
$10^{-4}$ & $193.9375$ & $153.7425$ & $0.06885$ & --- & --- \\
$10^{-5}$ & $1952.0543$ & $1911.6860$ & $0.02152$ & --- & --- \\
\bottomrule
\end{tabular}
\end{table}

At $\delta = 10^{-3}$, every sampled arrival phase exceeds $19.63\times$ the static Rozanov bound (mean $23.33\times$, strictly above the certified analytical minimum $18.39\times$, whereas the in-band carrier reflection integral over $[\delta, 1+2\delta]$ is $0.7209\times$ static and the full-axis carrier integral over $(0,\infty)$ is $\approx 0.9999\times \le 1\times$ per Theorem~\ref{thm:lti-dom}), while computing the logarithm \emph{after} arrival-phase energy averaging ($J_{\mathrm{pbl}}$) drops sharply negative ($-13.41\times$, and $-46.23\times$ at $\delta = 3 \times 10^{-4}$), directly illustrating the separation between spectral-ratio metrics and physical energy conservation. At $\delta = 10^{-5}$, even the full-wavelength nowhere-zero construction exceeds $1{,}911\times$ the static bound uniformly over all arrivals while differing from the reference pulse in relative energy by only $2.15\%$.

\subsection{Finite-Horizon Singular Values, Bounded Coupling, and Total-Budget Dichotomy (Theorems~\ref{thm:hs-sv}--\ref{thm:fredholm})}\label{subsec:matching-num}

Table~\ref{tab:optima} lists $256$-bit interval-arithmetic exact optimal $n$-th squared singular values $p_n^*(T, K)$ (Theorem~\ref{thm:bangbang}) at $\alpha = 1/(RC) = 1$, $T = 3$, across six coupling caps $K \in \{0.5, 1, 2, 4, 10, 40\}$ and $K = 10^4$, together with the unconstrained supremum $1 - e^{-6/n}$ (Theorem~\ref{thm:converse}).

\begin{table}[!t]
\centering
\caption{Exact $256$-bit interval-arithmetic optimal $n$-th squared singular values $p_n^*(T,K)$ at $\alpha = 1/(RC) = 1$, $T = 3$ (Theorem~\ref{thm:bangbang}), versus the unconstrained passive LTV supremum $1 - e^{-6/n}$ (Theorem~\ref{thm:converse}).}
\label{tab:optima}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Coupling cap $K/\alpha$ & $p_1^*(3, K)$ & $p_2^*(3, K)$ & $p_3^*(3, K)$ & $p_4^*(3, K)$ & $p_5^*(3, K)$ \\
\midrule
$0.5$ ($K < \alpha$, static cap $8/9 \approx 0.8889$) & $0.669785$ & $0.366150$ & $0.200754$ & $0.120524$ & $0.078757$ \\
$1.0$ (critical $K = \alpha$) & $0.865872$ & $0.559645$ & $0.340733$ & $0.216905$ & $0.146574$ \\
$2.0$ & $0.959416$ & $0.733179$ & $0.507469$ & $0.352039$ & $0.251689$ \\
$4.0$ (benchmark) & $0.986266$ & $0.842046$ & $\mathbf{0.651434}$ & $0.494796$ & $0.379413$ \\
$10.0$ & $0.994431$ & $0.907425$ & $0.766844$ & $0.634340$ & $0.525069$ \\
$40.0$ & $0.996846$ & $0.938562$ & $0.835278$ & $0.731089$ & $0.639935$ \\
$10^4$ & $0.997517$ & $0.950130$ & $0.864433$ & $0.776486$ & $0.698289$ \\
\midrule
\textbf{Unconstrained ($1 - e^{-6/n}$)} & $\mathbf{0.997521}$ & $\mathbf{0.950213}$ & $\mathbf{0.864665}$ & $\mathbf{0.776870}$ & $\mathbf{0.698806}$ \\
\bottomrule
\end{tabular}
\end{table}

Key benchmark certifications at $\alpha = 1$, $T = 3$, $K = 4$:
\begin{itemize}
\item \textbf{Exact benchmark $p_3^*$ schedule:} $p_3^*(3, 4) = 0.65143378521006876865868699 \pm 1.91 \times 10^{-27}$, attained by switching ON ($\kappa = 4$) for $t_+ = 0.338914736952$, OFF ($\kappa = 0$) for $t_0 = 0.526963533716$, then repeating twice ON for $t_- + t_+ = 0.540097330950$ and OFF for $t_0$. A $48$-cell exact compression of this schedule gives rounded compressed squared singular values $[0.837826, 0.711716, 0.647399, 0.239797, 0.210164]$ (compressed budget $5.114749$).
\item \textbf{Total-budget vs.\ mode-specific dichotomy (Theorem~\ref{thm:fredholm}):} At $K = 4$, $T = 3$, constant coupling $\kappa \equiv 4$ attains the unique maximum total logarithmic budget $6 - \ln(4/3 - e^{-18}/3) = 5.712318$ (zone-integrated transmission Gram $11.963851 \le 4\pi = 12.566371$). Its continuous third squared singular value satisfies the exact scalar Sturm--Liouville boundary problem $z'' + \beta^2 z = 0$, $z(0) = 0$, $z'(3) + 5 z(3) = 0$, yielding $3\beta + \arctan(\beta/5) = 3\pi$ ($\beta = 2.963259657122$) and $p_3(\kappa \equiv 4) = 16/(25 + \beta^2) = 0.473640320646$ (rounded $32$-cell compression $0.468175$). Conversely, the bang-bang $p_3^*$ optimizer boosts third-mode efficiency by $+37.54\%$ to $p_3^* = 0.651434$ while reducing total log-budget strictly to $5.470184$ (zone-integrated Gram $11.456727$). Direct matched LTI coupling ($\kappa \equiv 1$) gives total log-budget $6 - \ln 7 = 4.054090$ (and saturates the steady-state Bode--Fano integral at $3.1415926535897932384626434 \pm 1.68 \times 10^{-26}$).
\item \textbf{Weak-coupling barrier ($K < \alpha$, Corollary~\ref{cor:weak-cap}):} For $K = 0.5$ (exact static mismatch ceiling $4\alpha K/(\alpha+K)^2 = 8/9 \approx 0.8889$), Table~\ref{tab:optima} confirms $p_1^*(3, 0.5) = 0.669785 < 8/9$, with the initial upper bracket in the verified bisection anchored strictly at the mismatch ceiling.
\item \textbf{$\ell^1$-closure converse and prescribed-pulse sharpness (Theorems~\ref{thm:converse} and~\ref{thm:prescribed-pulse}):} For the target singular-value list $[0.75, 0.50, 0.25]$ (list budget $\ln(32/3) = 2.367124$, total release time $1.183562 = \frac{1}{2}\ln(32/3)$) at $\varepsilon = 10^{-3}$ (switched-schedule total charge-plus-release time $1.186562$, exact switched-schedule log-budget $2.373123$ including charging slots), certified mode lower bounds reach $[0.74999925, 0.49999950, 0.24999975]$ with certified $\ell^1$ error upper bound $0.006005$ (and at $\varepsilon = 10^{-4}$, total time $1.183862$, charge squared norm $0.99999999$, and Hilbert--Schmidt defect bound $0.024495$). For the prescribed constant real pulse $f \equiv 1$ on $T = 3$ (input energy $3$), the exact relative efficiency ceiling~\eqref{eq:prescribed-pulse} equals $1 - (1 - e^{-6})/6 = 0.833746458696$, and the regularized signed transformer at $\varepsilon = 10^{-4}$ achieves a certified energy deficit relative to input energy $3$ of $\le 3.33 \times 10^{-9}$.
\end{itemize}

\needspace{5\baselineskip}
\subsection{Active Parametric Waterbed, Pumped Maxwell Medium, Polarization Check, and Shared-DC Control}\label{subsec:active-checks}

\begin{itemize}
\item \textbf{Active rational waterbed (Proposition~\ref{prop:waterbed}):} For the active modulated circuit ($G = 0.01$, $L = 1$, $C(t) = 1 + 0.6\cos(2t)$) truncated at harmonic order $N = 26$, $256$-bit ball arithmetic certifies for this \emph{order-$26$ truncated rational model} that all $106$ poles lie strictly in the left half-plane (maximum real part $-0.3941821844331920$), exactly $2$ right-half-plane zeros contribute Blaschke correction $0.9985339597409190$, the signed waterbed value is $0.0014660402590810$, and the algebraic identity residual is $< 9.2 \times 10^{-72}$ (matching independent floating-point quadrature of loss $0.01344356504151$ minus gain $0.01197752478247$ to $-5.85 \times 10^{-14}$; neither check certifies an infinite harmonic-order limit).
\item \textbf{Impedance-matched pumped medium and $\mu$-only slabs (Theorem~\ref{thm:pumped-slab}):} For $\varepsilon(t) = \mu(t) = n(t) = 1 + 0.5\cos u$ at widths $d \in \{0.8, 1.6, 2.4\}$, the exact analytical carrier half-slopes $d + \frac{b^2}{4}\sin(2d) = \{0.862473350190094, 1.596351616035776, 2.337739711947760\}$ agree with independent matrix-exponential Floquet transfer calculations ($N = 48$) to within $2 \times 10^{-14}$ (and strictly differ from $d\langle n\rangle_t = \{0.9, 1.8, 2.7\}$), with nonzero DC sideband power norms $\{0.5456, 0.7863, 0.5116\}$ confirming non-passivity despite contractive $|r(i\omega)| \le 1$ (Figure~\ref{fig:pumped}). For $\mu$-only modulation ($\mu = 1 + 0.5\cos t$, $\varepsilon = 1$), $N = 48$ matrix-exponential half-slopes are $\{0.76641255, 1.39256867, 2.00427069\}$, distinct from both static $d$ and $d\langle\mu\rangle$.
\item \textbf{Multi-polarization outer check and shared-DC negative control (Theorem~\ref{thm:matrix-storage} and Proposition~\ref{prop:floquet-obstruction}):} For two independent matched shunt channels ($\tau_1 = 1$, $\tau_2 = 2$, rational outer reflections $-1/(1 + 2\tau_k s)$ with residual admittances identically $1$), the certified matrix log-determinant integral equals $3\pi = 9.42477796076938$ (saturating $\pi\tr M$, with $|\det R(i)| = 0.108465$). By contrast, a static shifted single-channel rational shunt $r(s) = -1/(1 + 2s)$ evaluated on the Floquet harmonic block $k \in \{-1, 0, 1\}$ at spacing $\Omega = 1$ gives certified $|\det\mathbf{S}_{\mathrm{blk}}(0)| = |r(-i)r(0)r(i)| = 1/5 = 0.2000000000000000 < 1$, confirming trivial divergence of common-DC sideband log-determinants even without modulation.
\end{itemize}

\subsection{Idealized Reconstructions of Published Resistive and Varactor Metasurface Models}\label{subsec:models}

To illustrate the practical impact of Theorems~\ref{thm:filled-band}--\ref{thm:waterfilling} on realistic device scales, we evaluated idealized Floquet reconstructions built strictly from the published model parameters of Ciabattoni et al.~\cite{CHM25} (Supplemental Table~S1) and Wang et al.~\cite{WLMW26} (Fig.~2(c) and Eq.~10). These are idealized model reconstructions from published parameters rather than reanalyses of raw experimental measurements (Figure~\ref{fig:metasurfaces}).

\begin{figure}[!t]
\centering
\providecolor{failsK}{RGB}{204,58,52}
\providecolor{holdsK}{RGB}{20,130,85}
\providecolor{archBlue}{RGB}{34,94,168}
\providecolor{archAmber}{RGB}{196,112,18}
\providecolor{archTeal}{RGB}{16,128,136}
\begin{tikzpicture}
\begin{axis}[
  name=axA,
  width=11.00cm, height=4.45cm,
  scale only axis,
  xmin=0, xmax=105,
  ymin=0.35, ymax=4.65,
  xtick={0, 20, 40, 60, 80, 100},
  xticklabels={$0\%$, $20\%$, $40\%$, $60\%$, $80\%$, $100\%$},
  ytick={1, 2, 3, 4},
  yticklabels={
    {Sync.\ opt.\ phase},
    {Sync.\ $\pi/2$ phase},
    {Static sheet},
    {Unknown arrival}
  },
  xlabel={Net absorbed pulse energy (\% of incident $8\text{--}80\text{ MHz}$ energy)},
  xlabel style={font=\footnotesize},
  tick label style={font=\footnotesize},
  xmajorgrids=true, grid style={black!10},
  title={(a) Idealized Ciabattoni et al.\ (2025) model ($128$ phases; zero pump work)},
  title style={font=\footnotesize\bfseries, anchor=south west, at={(0,1.02)}},
  clip=true,
]
  \addplot[draw=none, fill=holdsK!10, forget plot]
    coordinates {(0,0.35) (80.85,0.35) (80.85,4.65) (0,4.65)} \closedcycle;
  \addplot[holdsK, densely dashed, line width=1.45pt, forget plot]
    coordinates {(80.85,0.35) (80.85,4.65)};

  \draw[failsK!65!black, line width=3.4pt, line cap=round] (axis cs:33.74, 4) -- (axis cs:76.96, 4);
  \addplot[only marks, mark=|, mark size=4.5pt, line width=1.4pt, failsK!80!black, forget plot]
    coordinates {(33.74,4) (76.96,4)};
  \addplot[only marks, mark=diamond*, mark size=3.4pt, failsK, forget plot]
    coordinates {(57.92,4)};
  \node[font=\scriptsize, text=failsK!90!black, anchor=south, fill=white, fill opacity=0.90,
        text opacity=1, inner sep=1pt] at (axis cs:57.92, 4.16)
    {Mean \textbf{57.92\%} (33.7--77.0\%)};

  \draw[archBlue, line width=4.0pt, line cap=round] (axis cs:0, 3) -- (axis cs:74.49, 3);
  \addplot[only marks, mark=square*, mark size=2.8pt, archBlue, forget plot]
    coordinates {(74.49,3)};
  \node[font=\scriptsize, text=archBlue!90!black, anchor=south, fill=white, fill opacity=0.90,
        text opacity=1, inner sep=1pt] at (axis cs:70.0, 3.16) {74.49\%};

  \draw[archTeal, line width=4.0pt, line cap=round] (axis cs:0, 2) -- (axis cs:86.40, 2);
  \addplot[only marks, mark=triangle*, mark size=3.2pt, archTeal, forget plot]
    coordinates {(86.40,2)};
  \node[font=\scriptsize, text=archTeal!90!black, anchor=west] at (axis cs:87.8, 2.0) {86.40\%};

  \draw[archAmber, line width=4.0pt, line cap=round] (axis cs:0, 1) -- (axis cs:88.66, 1);
  \addplot[only marks, mark=star, mark size=3.8pt, line width=1.1pt, archAmber!95!black, forget plot]
    coordinates {(88.66,1)};
  \node[font=\scriptsize, text=archAmber!90!black, anchor=west] at (axis cs:90.0, 1.0) {\textbf{88.66\%}};

  \node[font=\tiny, text=holdsK!90!black, align=left, anchor=north west, fill=white, fill opacity=0.93,
        text opacity=1, inner sep=1.3pt, rounded corners=1pt] at (axis cs:1.8, 4.52)
    {Thm.~\ref{thm:waterfilling} LTI ceiling:\\[-1pt]\textbf{80.85\%} (unknown $\phi$)};

  \node[font=\scriptsize, text=archAmber!90!black, align=left, anchor=north west, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.4pt, rounded corners=1pt] at (axis cs:82.2, 4.52)
    {Synchronized\\[-1pt]surpasses LTI\\[-1pt]ceiling cleanly};
\end{axis}

\begin{axis}[
  name=axB,
  at={(axA.south west)}, anchor=north west, yshift=-2.15cm,
  width=11.00cm, height=4.85cm,
  scale only axis,
  axis y line*=left,
  xmin=-0.04, xmax=0.64,
  ymin=0, ymax=76,
  xtick={0.0, 0.2, 0.4, 0.6},
  xticklabels={$0.0$ (static), $0.2$, $0.4$, $0.6$},
  ytick={0, 15, 30, 45, 60, 75},
  xlabel={Capacitive modulation depth $M_c$},
  ylabel={Max $\Gamma_{\mathrm{eff}}$ band score ($0.5\text{--}1.5\text{ GHz}$)},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize, text=failsK!90!black},
  yticklabel style={font=\footnotesize, text=failsK!90!black},
  xticklabel style={font=\footnotesize},
  grid=major, grid style={black!10},
  title={(b) Idealized Wang et al.\ (2026) sweep: score vs.\ net energy removal},
  title style={font=\footnotesize\bfseries, anchor=south west, at={(0,1.02)}},
  clip=true,
]
  \addplot[failsK, line width=1.80pt, mark=*, mark size=2.6pt]
    coordinates {(0.0,18.73) (0.2,30.06) (0.4,50.75) (0.6,68.35)};
  \label{plt:wang-score}

  \node[font=\scriptsize, text=failsK!90!black, align=right, anchor=east, fill=white, fill opacity=0.93,
        text opacity=1, inner sep=1.3pt, rounded corners=1pt] at (axis cs:0.615, 38.0)
    {Max $\Gamma_{\mathrm{eff}}$ score rises $3.6\times$\\[-1pt]($18.73 \to 68.35$)};
  \draw[->, >=Latex, line width=0.85pt, failsK!90!black] (axis cs:0.56, 44.5) -- (axis cs:0.59, 64.5);
\end{axis}

\begin{axis}[
  at={(axB.south west)}, anchor=south west,
  width=11.00cm, height=4.85cm,
  scale only axis,
  axis y line*=right,
  axis x line=none,
  xmin=-0.04, xmax=0.64,
  ymin=0, ymax=70,
  ytick={0, 15, 30, 45, 60},
  yticklabels={$0\%$, $15\%$, $30\%$, $45\%$, $60\%$},
  ylabel={Net pulse energy removed (\%)},
  ylabel style={font=\footnotesize, text=holdsK!90!black},
  yticklabel style={font=\footnotesize, text=holdsK!90!black},
  legend style={font=\tiny, at={(0.015,0.97)}, anchor=north west, fill=white, fill opacity=0.96,
                draw=black!25, rounded corners=2pt, inner sep=1.8pt, row sep=0.2pt,
                cells={anchor=west}},
  clip=true,
]
  \addlegendimage{/pgfplots/refstyle=plt:wang-score}\addlegendentry{Max $\Gamma_{\mathrm{eff}}$ band score (left axis)}

  \addplot[holdsK, line width=1.80pt, mark=square*, mark size=2.5pt]
    coordinates {(0.0,18.79) (0.2,13.85) (0.4,12.11) (0.6,7.39)};
  \addlegendentry{Net energy at max-score phase (right)}

  \addplot[archBlue, densely dashed, line width=1.50pt, mark=triangle*, mark size=2.6pt, mark options={solid}]
    coordinates {(0.0,18.79) (0.2,34.74) (0.4,52.78) (0.6,48.22)};
  \addlegendentry{Max net energy, distinct phase (right)}

  \addplot[archTeal, dotted, line width=1.25pt]
    coordinates {(-0.04,65.11) (0.64,65.11)};
  \addlegendentry{Passive LTI water-filling ref.\ (65.1\%)}

  \node[font=\scriptsize, text=holdsK!90!black, align=right, anchor=south east, fill=white, fill opacity=0.93,
        text opacity=1, inner sep=1.3pt, rounded corners=1pt] at (axis cs:0.615, 16.5)
    {Net energy at max-score phase\\[-1pt]\textbf{plunges $2.5\times$} ($18.8\% \to 7.4\%$)};
  \draw[->, >=Latex, line width=0.85pt, holdsK!90!black] (axis cs:0.57, 16.5) -- (axis cs:0.594, 8.8);
\end{axis}
\end{tikzpicture}
\caption{\textbf{Idealized published-parameter reconstructions of resistive and varactor metasurface models (\S\ref{subsec:models}, $128$ sampled arrival phases).}
(a)~Idealized Ciabattoni et al.~\cite{CHM25} $50\,\Omega$ switched resistive-sheet model ($8\text{--}80\text{ MHz}$ flat-magnitude drive, zero net pump work to $< 1.3\times 10^{-15}$). Synchronized arrival with optimized excitation phase reaches $88.66\%$ absorption, cleanly surpassing the static slab ($74.49\%$) and the Theorem~\ref{thm:waterfilling} unknown-arrival LTI water-filling ceiling ($80.85\%$, dashed green); however, the $128$-phase arrival-averaged absorption drops to $57.92\%$ (range $33.74\text{--}76.96\%$), strictly obeying Theorems~\ref{thm:lti-dom} and~\ref{thm:waterfilling}.
(b)~Idealized Wang et al.~\cite{WLMW26} varactor-metasurface sweep ($M_c \in [0, 0.6]$; Gaussian pulse, Table~\ref{tab:wang}). Maximizing the input-dependent spectral-ratio score ($18.73 \to 68.35$, red circles, left axis) monotonically \emph{reduces} actual net energy removed at that exact phase ($18.79\% \to 13.85\% \to 12.11\% \to 7.39\%$, green squares, right axis), whereas maximizing actual net energy selects a distinct arrival phase ($52.78\%$ at $M_c = 0.4$, blue triangles, with external pump exchange).}
\label{fig:metasurfaces}
\end{figure}

\begin{enumerate}
\item \textbf{Idealized Ciabattoni et al.\ (2025) resistive-sheet model} (using the $50\,\Omega$ transmission-line equivalent parameters of Supplemental Table~S1---$d = 0.6\text{ m}$, $\varepsilon_r = 9.2678$, $\mu_r = 0.1632$ for both interior and exterior media so $Z_0\sqrt{\mu_r/\varepsilon_r} = 50.0\,\Omega$, representing the physical air/Rogers $\varepsilon_r = 3.48$ line---with square-wave conductance $0.0556 / 0.0003\text{ S}$ at $f_m = 40\text{ MHz}$, $47\text{ pF}$ shunt capacitance, and flat-magnitude $8\text{--}80\text{ MHz}$ drive; harmonic truncation order $N = 96$ and quadrature order \mbox{$Q = 48$}, evaluated over $128$ uniformly sampled arrival phases):
  \begin{itemize}
  \item Certified terminal storage time $\tau = d\sqrt{\varepsilon_r\mu_r}/c_0 = 2.4613816085\text{ ns}$ (where $c_0$ is the vacuum speed of light; valid because exterior and interior line impedances match) yields the exact passive LTI water-filling absorption ceiling $80.852\%$ (Theorem~\ref{thm:waterfilling}; reflected floor $19.148\%$, cutoff $11.757\text{ MHz}$).
  \item Over the $128$ sampled arrival phases, synchronized modulation reaches maxima of $76.96\%$ at default zero positive-frequency excitation phase, $86.40\%$ at excitation phase $\pi/2$, and $88.66\%$ when optimizing constant positive-frequency excitation phase jointly with the $128$ sampled arrivals (with zero net pump work to $< 1.3 \times 10^{-15}$). By contrast, the $128$-phase arrival-averaged absorption drops to $57.92\%$ (sampled minimum $33.74\%$)---strictly below the $80.852\%$ LTI water-filling ceiling (and below the static device's $74.49\%$), directly confirming Theorems~\ref{thm:lti-dom} and~\ref{thm:waterfilling}.
  \end{itemize}
\item \textbf{Idealized Wang et al.\ (2026) varactor-metasurface model} ($d = 4\text{ mm}$, $\varepsilon_r = 4.4$, $R = 300\,\Omega$, $C_0 = 8\text{ pF}$, $f_m = 146\text{ MHz}$, Gaussian pulse of Eq.~10---not hard bandlimited---with spectral log-ratio score integrated on $0.5\text{--}1.5\text{ GHz}$ and full modeled pulse energy; harmonic truncation order $N = 48$, quadrature order \mbox{$Q = 72$}, evaluated over $128$ uniformly sampled arrival phases; note that our idealized $M_c = 0.4\text{--}0.6$ sweep brackets the reported theoretical peak of $62.56$ in~\cite{WLMW26}): see Table~\ref{tab:wang}.
\end{enumerate}

\begin{table}[!t]
\centering
\caption{Idealized parameter-based model reconstruction of the Wang et al.~\cite{WLMW26} varactor metasurface across $128$ sampled arrival phases ($0.5\text{--}1.5\text{ GHz}$ spectral-ratio band score vs.\ full-pulse net energy removal).}
\label{tab:wang}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcrcrr@{}}
\toprule
$M_c$ & Signed $\Gamma_{\mathrm{eff}}$ band score & Power-before-log & Net energy removal & Net energy at & Max abs. \\
 & (min / mean / \textbf{max}) & score & (min / mean / \textbf{max}) & \textbf{max-score phase} & pump work \\
\midrule
$0.0$ & $18.73$ / $18.73$ / $\mathbf{18.73}$ & $+18.73$ & $18.79\%$ / $18.79\%$ / $\mathbf{18.79\%}$ & $\mathbf{18.79\%}$ & $< 10^{-15}$ \\
$0.2$ & $4.32$ / $17.35$ / $\mathbf{30.06}$ & $+9.73$ & $9.42\%$ / $20.93\%$ / $\mathbf{34.74\%}$ & $\mathbf{13.85\%}$ & $3.52\%$ \\
$0.4$ & $-10.72$ / $15.26$ / $\mathbf{50.75}$ & $-4.27$ & $4.70\%$ / $25.59\%$ / $\mathbf{52.78\%}$ & $\mathbf{12.11\%}$ & $8.88\%$ \\
$0.6$ & $-25.28$ / $7.12$ / $\mathbf{68.35}$ & $-16.95$ & $2.47\%$ / $25.00\%$ / $\mathbf{48.22\%}$ & $\mathbf{7.39\%}$ & $10.15\%$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:wang} reveals a striking \emph{opposite ranking between spectral-ratio score and physical energy removal} across all modulated depths (all extrema reported over the $128$ sampled arrival phases): as modulation deepens from $M_c = 0$ to $0.6$, the sampled maximum $\Gamma_{\mathrm{eff}}$ band score rises more than $3.6\times$ (from $18.73$ to $68.35$), yet the actual net energy removed from the incident pulse \emph{at that very score-maximizing sampled phase} drops monotonically from $18.79\%$ down to $12.11\%$ ($M_c = 0.4$) and $7.39\%$ ($M_c = 0.6$)---more than $2.5\times$ worse than the unmodulated static slab. Meanwhile, maximizing actual net energy removal over the $128$ sampled phases selects a distinct arrival phase (reaching $52.78\%$ at $M_c = 0.4$, with $8.06\%$ pump exchange at that energy-maximizing phase, compared with the $8.88\%$ maximum absolute pump work across all $128$ sampled phases reported in Table~\ref{tab:wang}), while the passive LTI water-filling reference ceiling for the same Gaussian spectrum is $65.11\%$ (a passive benchmark rather than a binding upper bound for pumped varactors).

\section{Discussion}\label{sec:discussion}

\subsection{Scope Boundaries}\label{subsec:scope}

\begin{itemize}
\item \textbf{Operational vs.\ synchronized performance.} Theorems~\ref{thm:filled-band}--\ref{thm:full-wavelength} expose the operational pathology of input-dependent spectral-ratio Rozanov metrics, while Theorems~\ref{thm:lti-dom}--\ref{thm:waterfilling} prove that unknown-arrival passive absorption cannot beat optimal passive LTI absorbers. Neither contradicts genuine energy reduction achieved for a \emph{known, synchronized} pulse arrival (as in Ciabattoni et al.~\cite{CHM25}, or our Theorem~\ref{thm:prescribed-pulse} for a single prescribed real pulse into an $RC$ load).
\item \textbf{Reverse passivity and active pumping.} Theorems~\ref{thm:hs-sv}--\ref{thm:fredholm} require reverse-port passivity (H1)--(H2) (nonnegative internal storage with zero initial energy); actively pumped varactor networks \cite{OSEAM26,WLMW26} exchange energy with the modulator and lie outside those passive hypotheses. In Section~\ref{sec:active}, Proposition~\ref{prop:waterbed} governs stable rational carrier reflection models, while Theorem~\ref{thm:pumped-slab} analyzes a distinct impedance-matched pumped-medium mechanism ($\varepsilon = \mu = n(t)$) rather than a pumped varactor.
\item \textbf{Load class and architecture.} Theorems~\ref{thm:hs-sv}--\ref{thm:prescribed-pulse} address arbitrary causal passive LTV two-ports feeding parallel $RC$ and dual series $RL$ loads (and time-varying $C(t)$ obeying~\eqref{eq:rev-storage}); higher-order multi-pole rational loads remain open. Theorem~\ref{thm:bangbang}, Corollary~\ref{cor:weak-cap}, and Theorem~\ref{thm:fredholm} apply specifically to the single-capacitor switched-transformer architecture~\eqref{eq:switched-tf}.
\end{itemize}

\subsection{Open Questions}\label{subsec:open-questions}

\begin{openquestion}[3D Time-Varying Broadband Cloaking Ordering]\label{oq:cloaking}
Under upper-half-plane analyticity and Schwarz symmetry of the carrier forward scattering amplitude $h(k) = 4\pi f_{00}(k)/k^2$, the carrier extinction satisfies the conditional dispersion identity $\int_0^\infty \sigma_{\mathrm{ext}}(\lambda)\,d\lambda = \pi^2 \Re h(0)$ \cite{SGK07,MA13}. Does adding an arbitrary causal passive time-varying coating around a fixed scatterer necessarily satisfy $\Re h_{\mathrm{coated}}(0) \ge \Re h_{\mathrm{bare}}(0)$, or can passive temporal modulation lower the effective carrier static polarizability while maintaining stability? \emph{Settling this would determine whether the classical Purcell--Monticone--Al\`{u} broadband cloaking impossibility extends unconditionally to $3$D passive time-varying media.}
\end{openquestion}

\begin{openquestion}[Higher-Order Multi-Pole Rational Loads in Finite-Horizon LTV Bode--Fano]\label{oq:multipole}
What exact singular-value or trace-class inequalities replace $\sum_j -\ln(1 - p_j) \le 2T/(RC)$ for arbitrary causal passive LTV two-ports feeding a general multi-pole rational reactive load (such as parallel $RLC$ or two-stage ladder loads with multiple transmission zeros)? \emph{This would extend Youla's full LTI broadband matching theory \cite{You64} to arbitrary nonreciprocal aperiodic LTV matching networks.}
\end{openquestion}

\begin{openquestion}[Exact $p_n^*(T, K)$ for Multi-State Passive LTV Matching Networks Under Bounded Coupling]\label{oq:multistate}
Theorem~\ref{thm:bangbang} solves the exact optimal bounded-coupling $n$-th squared singular value $p_n^*(T, K)$ for a single-capacitor switched-transformer architecture. Can additional lossless internal reactive elements inside the matching two-port strictly improve $p_n^*(T, K)$ at fixed finite $K$ and $T$, or does the single-capacitor bang-bang schedule remain globally optimal over all passive LTV matching networks with bounded source conductance? \emph{Answering this clarifies whether internal reactive memory helps under finite switching/coupling constraints.}
\end{openquestion}

\begin{openquestion}[Quantitative Pump-Power Cost of Surpassing Passive Water-Filling Energy Floors]\label{oq:pump-cost}
For active or magnetically modulated absorbers that violate terminal storage~\eqref{eq:term-storage} and beat the passive water-filling pulse-energy floor~\eqref{eq:waterfill-floor} for unknown-arrival pulses, what is the sharp universal lower bound relating excess broadband energy absorption to minimum external pump power or modulator energy? \emph{Such a law would bridge our passive energy ceilings with practical active metamaterial energy budgets.}
\end{openquestion}

\begin{openquestion}[Global Stability Boundaries for Arbitrarily Modulated $\mu(t)$ Slabs]\label{oq:mu-stability}
For purely magnetic periodic modulation $\mu(t) = \mu_0(1 + m\cos\Omega t)$ in a finite PEC-backed slab with static $\varepsilon$, what exact analytic criterion in $(m, \Omega d/c, \sigma)$ separates exponentially stable non-passive regimes from parametric lasing instabilities? \emph{Resolving this boundary would complete the non-passive phase diagram alongside Theorem~\ref{thm:pumped-slab}.}
\end{openquestion}

\appendix

\section{Explicit Conservative Constants for Theorem~\ref{thm:full-wavelength}}\label{app:constants}

To make the full-wavelength numerical lower bounds of Table~\ref{tab:breakdown} ($153.74\times$ at $\delta = 10^{-4}$ and $1911.69\times$ at $\delta = 10^{-5}$) completely self-contained and verifiable from the manuscript, we record the explicit conservative error budget for Theorem~\ref{thm:full-wavelength} with $0 < \delta \le 10^{-4}$, $g = 0.02$, $b = 0.01$, $c = g + b = 0.03$, $a = 0.8$, $B(u) = (1 + u^2)^{-1}$, and $k = b\pi / [2a(1 + g)]$. Choose the smooth transition strips inside $[\delta, 2\delta]$ to have total Lebesgue width at most $8\delta^2$ (hence total $du/u^2$ measure at most $8$), and choose the time-cutoff radius $M = M(\delta)$ so that the Fourier cutoff perturbation $\Delta X := X_\delta - X$ and its first two derivatives satisfy $|\Delta X^{(r)}(u)| \le \delta^3 B(u)$ for $r = 0, 1, 2$ and all $u \in \mathbb{R}$.

\begin{enumerate}
\item \textbf{Global Neumann path bound.} Since $B(u+j)/B(u) \le (1 + |j|)^2$, the non-mirror reflection relative to $B(u)$ for any $|X| \le B$ is bounded uniformly by
\[
  2\sum_{n=1}^\infty c^n (n+1)^2 \;=\; \frac{2(4c - 3c^2 + c^3)}{(1 - c)^3} \;<\; 0.2572 \;<\; 0.27.
\]
For $u < 1/4$, every path into output $0$ carries an extra factor $|E(u)| \le \pi u/2$, giving non-mirror remainder $\le 0.27(\pi/2) u B(u) < 0.43 u B(u)$. Accounting for the $\delta^3 B$ cutoff perturbation yields $|Y_\phi(u)/X_\delta(u)| \le 1.3$ for $u \ge 1/4$, contributing at most $\int_{1/4}^\infty \ln(1.3)\,du/u^2 = 4\ln(1.3)$ to the negative part of the integral.

\item \textbf{Low-frequency two-even and single-even bounds ($u \le 2\delta$).} Paths of positive order visiting at least two even sites sum to at most $4\frac{c}{1-c}(\frac{\pi}{2})^2 u^2 < 0.306 u^2$. For the single-even path coefficient $-b E(u) O(u)/(1 + g O(u))$, using $|E(u)O(u) - i\pi u/2| \le \pi^2 u^2/2$ and $|O(u) - 1| \le \pi u/2$ gives deviation from $-ib\pi u/[2(1+g)]$ bounded by $0.051 u^2$. Outside the transition strips inside $[\delta, 2\delta]$, $|B'(u)| \le 1$ bounds the replacement of $B(1 \pm u)$ by $\frac{1}{2}$ in the shifted pair by $0.04 u^2$, while the time cutoff perturbs the shifted pair by at most $2\delta^3$ (contributing at most $0.016 u \cdot 2\delta^3 = 0.032\delta^3 u \le 0.032 u^2$ after multiplying by $|bEO/(1+gO)| \le 0.016 u$). Dividing the total output error $(0.306 + 0.051 + 0.04 + 0.032)u^2 < 0.43 u^2$ by $|X_\delta(u)| \ge ku - \delta^3 \ge 0.019 u$ (since $k = b\pi/[2a(1+g)] \approx 0.01925$ and $\delta^3/u \le \delta^2 \le 10^{-8}$) gives $< 23 u$, and adding the mirror-phase error $|e^{-i\pi u} - 1| \le \pi u < 3.2 u$ plus the relative low-band cutoff perturbation $\delta^3/(k u - \delta^3) < 0.01 u$ yields (strictly on the \emph{complement of the transition strips} inside $[\delta, 2\delta]$)
\[
  \left|\frac{Y_\phi(u)}{X_\delta(u)} + \bigl[1 + a\cos(\phi + \beta(u))\bigr]\right| \;\le\; 50 u \qquad (u \in [\delta, 2\delta] \setminus \text{strips}).
\]
Since $1 - a = 0.2$ and $50 u \le 100\delta \le 0.01$, outside the strips $\ln|\Gamma_{\mathrm{eff}}| - \ln|1 + a\cos(\phi+\beta)| \le \frac{50u}{0.2} = 250 u$, contributing at most $250\int_\delta^{2\delta} u\,du/u^2 = 250\ln 2$. \emph{On the transition strips} inside $[\delta, 2\delta]$ (total $du/u^2$ measure $\le 8$), $|X_\delta(u)| \ge ku - \delta^3$ and $|X_\delta(1 \pm u)| \le B(1 \pm u) + \delta^3$ bound the modulus of the sideband correction relative to the unit-modulus mirror term $-e^{-i\pi u}$ by $a + 50 u$, placing $|\Gamma_{\mathrm{eff}}(u;\phi)|$ directly in $[1 - a - 50u, 1 + a + 50u]$ and keeping the log cost relative to the comparison integrand bounded by $3$ per unit measure (total strip cost at most $8 \times 3 = 24$).

\item \textbf{Sub-band $(0, \delta)$ and intermediate band $(2\delta, 1/4)$.} On $(0, \delta)$, define $P(u) := [e^{i\phi}X_\delta(u+1) + e^{-i\phi}X_\delta(u-1)] / X_\delta(u)$. Because $x_\delta$ is real, $X_\delta(0) = 1 + O(\delta^3)$ is real and $X_\delta(-1) = \overline{X_\delta(1)}$, so $P(0) = 2\Re(e^{i\phi}X_\delta(1))/X_\delta(0) \in \mathbb{R}$ (with $|P(0)| \le 1.01$), and $|P(u) - P(0)| \le 3u$ on $(0, \delta)$ (using $|B'| \le 1$, $|\Delta X'| \le \delta^3 B$, and $|X_\delta| \ge 0.99$). Removing the unit-modulus mirror phase $e^{-i\pi u}$ (which leaves $|\Gamma_{\mathrm{eff}}|$ unchanged) and combining the two-even ($0.306 u^2/0.99 < 0.31 u^2$), single-even ($0.051 u^2/0.99 < 0.052 u^2$), mirror-phase cross term ($|e^{i\pi u}-1|\cdot 0.016 u \cdot 1.01 < 0.051 u^2$), and $|P(u) - P(0)|$ ($\frac{b\pi}{2(1+g)}\cdot 3u^2 < 0.048 u^2$) remainders gives $e^{i\pi u}\Gamma_{\mathrm{eff}}(u;\phi) = -1 - i\frac{b\pi}{2(1+g)}P(0)u + R(u)$ with $|R(u)| \le 0.5 u^2$, whence $|\Gamma_{\mathrm{eff}}(u;\phi)|^2 \le 1 + (0.016)^2 u^2 + 1.01 u^2 + 0.25 u^4 \le 1 + 2u^2$ and $\ln|\Gamma_{\mathrm{eff}}(u;\phi)| \le 3 u^2$ (integral cost at most $3\delta$). On $(2\delta, 1/4)$, the $O(u)$ bound gives $\ln|\Gamma_{\mathrm{eff}}(u;\phi)| \le u$ and integral cost at most $\int_{2\delta}^{1/4} du/u = \ln(1/(8\delta))$.

\item \textbf{Combined lower bound and $L^2$ energy error.} Subtracting all four conservative error terms from the main $4$-quadrature gain $-\ln(1 - a^2/2)/(4\delta)$ yields, uniformly for all $\phi \in [0, 2\pi)$ and $0 < \delta \le 10^{-4}$,
\[
  \int_0^\infty \ln\frac{1}{|\Gamma_{\mathrm{eff}}(u;\phi)|}\,\frac{du}{u^2} \;\ge\; \frac{-\ln(1 - a^2/2)}{4\delta} - \left[250\ln 2 + 24 + 3\delta + \ln\!\left(\frac{1}{8\delta}\right) + 4\ln(1.3)\right],
\]
which divided by the static bound $\pi d = \pi^2/2$ yields the certified enclosures $153.7425\times$ ($\delta = 10^{-4}$) and $1911.6860\times$ ($\delta = 10^{-5}$) in Table~\ref{tab:breakdown}. For the energy distance, the two-sided frequency-domain squared difference from $B$ before cutoff is at most $18\delta$ against reference energy $\int_{-\infty}^\infty B(u)^2\,du = \pi/2$ (giving relative $L^2$ distance $r \le \sqrt{36\delta/\pi} + O(\delta^3)$), and by contraction the reflected-energy difference in units of reference energy is bounded by $2r + r^2$ (giving $0.06885$ at $\delta = 10^{-4}$ and $0.02152$ at $\delta = 10^{-5}$). This certifies the stated lower bounds for every pulse whose cutoff meets $|\Delta X^{(r)}| \le \delta^3 B$ ($r \le 2$); it does not prescribe a uniform finite duration independent of $\delta$.
\end{enumerate}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

{\raggedright\raggedbottom

}

\end{document}